\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=25mm,vmargin=23mm]{geometry}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks[1]
\newcommand{\PaperTitle}{Dense induced paths in the Boolean lattice, the second term for clique covers and optimal cycle filtering}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{17}{21}\selectfont \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 28 December 2026}
\newcommand{\ph}{\varphi}

\newcommand{\law}{\mathcal P}
\newcommand{\starP}{P_{\!*}}

\newcommand{\RR}{\mathbb R}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
The edge clique cover numbers of the complements of $N$-vertex paths
and cycles are $\log_2 N+\tfrac12\log_2\log_2 N+O(1)$. Our upper bound
matches the known lower coefficient $1/2$. We also answer Ning's question on induced paths.
Let $w(s)$ be the largest number of $s$-sets on an induced path in the
bipartite disjointness graph of $s$-sets and $(s-1)$-sets of $[2s]$.
We prove $w(k+c)\ge 2\binom{2k}k+1$ for $c\ge127$ and all $k\ge0$,
and for $c\ge120$ when $k\ge500$.
Our construction gives induced cycles between Boolean levels $k,k+1$
on $d$ points visiting any number of $k$-sets from three up to a
positive fraction of the level when $k/d$ stays away from zero and one.
Counting maximal chains bounds the fraction by $(d-k)/(d-1)$.

Two observers see opposite ends of independent samples from a
three-edge path with positive edge probabilities $x,z,y$ in path
order. They accept or reject their words using independent private
randomness. The optimal probability of selecting a uniform $2n$-cycle
on the original words is $\Theta(n^{1-1/\rho}(\log n)^{-1/(2\rho)})$,
where $x^\rho+y^\rho=1$. We also obtain matching bounds under
logarithmic sample budgets. After normalization the optimum drops
by a fixed factor infinitely often if $\log x/\log y$ is rational
or the budget strictly reduces the exponent. For equiprobable edges
the upper limit is at least three times the positive lower limit.

For any nonempty finite set of observers and fixed target law $q$,
the optimal success probability as a function of the source law
is the least separately marginally concave majorant of
$\mathbf 1_{\{q\}}$. It is multiplicative under independent products.
\end{abstract}

\section{How much of one level can an induced cycle visit?}\label{sec:intro}

List distinct $k$-subsets $S_0,\ldots,S_{n-1}$ of $[d]$. Between
successive sets insert $T_j=S_j\cup S_{j+1}$. To get an induced
path in the inclusion graph of levels $k,k+1$, we want
\begin{equation}\label{eq:clean}
 |T_j|=k+1,\qquad S_i\subseteq T_j\ \Longleftrightarrow\ i\in\{j,j+1\}.
\end{equation}
For a cycle, take $n\ge3$ and read the indices modulo $n$.
The $T_j$ are then distinct, since each sees a different pair.
The difficulty comes from a single step. Among all the $k$-subsets
of its union, only the two endpoints may occur anywhere on the list.

\begin{theorem}[Dense paths and cycles]\label{thm:dense}
For every $0<\delta<1/2$ there are $c_\delta>0$ and $d_\delta$
such that for every $d\ge d_\delta$ and $\delta d\le k\le(1-\delta)d$
there is a path satisfying~\eqref{eq:clean} on at least
$c_\delta\binom dk$ lower vertices. There is a cycle satisfying
the same condition for every integer $3\le n\le c_\delta\binom dk$.
\end{theorem}

\smallbreak
\begin{samepage}
For a finite simple graph $G$, let $\operatorname{cc}(G)$ be the least number of
cliques covering its edges. Write $P_N,C_N$ for the path and cycle
on $N$ vertices. Denote by $w(s)$ the maximum number of $s$-sets on
an induced path in the bipartite graph joining disjoint $s$-sets
and $(s-1)$-sets of $[2s]$.

\begin{theorem}[Disjointness and clique covers]\label{thm:ning}
For nonnegative integers $k,c$,
\begin{equation}\label{eq:level-shift}
 w(k+c)\ge 2\binom{2k}k+1
 \quad\text{if } c\ge127\ \text{ or }\ (k\ge500\text{ and }c\ge120).
\end{equation}
For $s=k+c$ in this range, a cycle satisfying~\eqref{eq:clean}
on levels $s,s+1$ of $[2s]$ exists for every lower count
$3\le n\le 2\binom{2k}k+1$.
Moreover, $w(s)=\Theta(\binom{2s}s)$. For $G_N=P_N$ or $C_N$,
\begin{equation}\label{eq:cc}
 \operatorname{cc}(\overline{G_N})=
 \log_2 N+\tfrac12\log_2\log_2 N+O(1).
\end{equation}
In each case the difference from $\log_2 N$, divided by
$\log_2\log_2 N$, converges to $1/2$.
\end{theorem}
\end{samepage}

Ning~\cite[Thms.~1.3, 1.4 and 3.1]{ning} proved
$w(s)\ge4^s/(2048s^{5/2})$ for $s\ge6$ and obtained the order
$\Theta(\log\log N)$ of the correction in~\eqref{eq:cc}.
He asked two questions~\cite[\S6]{ning}.
Could one replace his logarithmic level increase by an absolute
constant $c$ with $w(k+c)\ge\binom{2k}k$ for all large $k$?
Do the two normalized corrections in Theorem~\ref{thm:ning} converge,
and if so to what limits?
Ning~\cite[p.~2 and \S6]{ning} credits de Caen, Gregory and Pullman
with the lower coefficient $1/2$. We prove both bounds in~\eqref{eq:cc},
reducing Ning's upper coefficient from $5/2$ to $1/2$
with $O(1)$ error.

\paragraph{Set families and clique covers.}
Sections~\ref{sec:recursion}--\ref{sec:count} prove
Theorem~\ref{thm:dense}. A block of positions identifies a transition
between two recursive calls and becomes available for data again
inside each call. Section~\ref{sec:odd} sharpens the count near the
middle to prove~\eqref{eq:level-shift}. Sections~\ref{sec:crowns}
and~\ref{sec:covers} prove~\eqref{eq:cc} using only set families.

\paragraph{Why prescribe a level?}
A height-two crown has $n$ lower elements $S_i$ and $n$ upper
elements $T_j$, with $S_i<T_j$ exactly when $i\in\{j,j+1\}$
modulo $n$. A Boolean embedding may use sets of varying sizes.
The minimum dimension
of a Boolean lattice containing this order has been studied even
without size constraints~\cite[\S8]{trotter}. The sizes matter
when the labels are words observed at two ends of a random edge.
Label the vertices on each side by $0,1$. The edges
$10,00,01$ in path order have positive probabilities $x,z,y$
summing to one. Thus $x,y$ are the masses of the two pendant edges.
An observed pair of words has positive mass precisely when the
ones on the left are contained in the zero positions on the right.
Keeping lists of words on both sides therefore selects a crown
exactly when the surviving support is a cycle.
At adjacent levels $k,k+1$ every edge of a crown on $d$ positions
has probability $x^k y^{d-k-1}z$.

Section~\ref{sec:cycles} computes the optimum on fixed lists of
varying weights. Section~\ref{sec:rates} optimizes over lists and
sample counts. The least feasible count is precisely the
$2$-dimension estimated in Section~\ref{sec:crowns}.

\paragraph{Can a leading constant exist?}
The answer depends on more than the order of growth. In
Section~\ref{sec:peaks} we show that a rational ratio of the two
pendant log masses rules out a leading constant, with or without a
logarithmic budget above the feasibility threshold. A budget that
strictly reduces the exponent has the same effect even for irrational
ratios. In these cases, for all large $n$, whenever the optimal log mass per edge
decreases from $n$ to $n+1$, it drops by at least a fixed positive
amount. The correction that turns it into the log of the normalized
optimum changes by $o(1)$ per step.

\paragraph{From cycles to fixed targets.}
Sections~\ref{sec:setup}--\ref{sec:observers} ask how well observers
can select a prescribed law and whether testing two independent
instances together improves their chances. The appendices give
explicit constructions for smaller cycles.

\section{Reusing transition coordinates}\label{sec:recursion}

We construct a list with a variable data part and a single marked
position. At a branch we split the data positions into a block
$B$ and a tail. Each chosen subset $A\subseteq B$ leads to a
recursive visit with $A$ fixed. The tail can store a code that
identifies the entire outgoing transition from $A$. Inside a visit
those same positions are available for ordinary data. This lets
us visit the subsets in any order.

We first specify how long a traversal must be. Its lower bound
$g(d,k)$ may be real and even negative. Here and in the recurrence
below $d$ counts only data positions, excluding markers. Fix a
positive integer $h$. Say that $g$ satisfies~\eqref{eq:rec} if,
for every $d,k\ge0$ with $g(d,k)>1$ and $b=\lfloor d/h\rfloor$,
each block $B$ of size $b$ satisfies
\begin{equation}\label{eq:rec}
 \begin{aligned}
 & b>0,\qquad 2b\le k,\qquad k+4b\le d,\\
 & g(d,k)\le
 \sum_{\substack{A\subseteq B\\|A|\ge2}}g(d-b,k-|A|).
 \end{aligned}
\end{equation}

\begin{lemma}[Traversal]\label{lem:traversal}
If $g$ satisfies~\eqref{eq:rec} and $k+2b\le d$, there is a path
satisfying~\eqref{eq:clean} on $d+24$ positions, of weight $k+1$,
with at least $g(d,k)$ lower vertices.
\end{lemma}

\paragraph{Runs and switches.}
A state is a $k$-set of data together with one marker.
A run with fixed marker changes the data from $X$ to $Y$ by
exchanging elements of $X\setminus Y$ one at a time for those of
$Y\setminus X$. Include both endpoints, using a singleton for
$X=Y$. The run has no repetitions. No state preceding both endpoints of a step
is contained in their union, since it contains a point already
removed. Every state following both endpoints contains a point
added after that step.
A switch changes the marker at identical data. The only marked
states contained in its union are the two endpoints. Thus we need to check uniqueness
and exclude extra containments only within single-marker steps.

\paragraph{Blocks and endpoints.}
Fix a depth parity $i$ and induct on $d$ over all allowed weights
at once. Choose a single block $B$ of size $b$ before choosing the
weight. If $b=0$, take $B$ and the next block $N$ empty.
Otherwise all children use the same tail of $t=d-b<d$ positions
with depth parity $1-i$. By induction they share the same next
block $N$ of size $\lfloor t/h\rfloor\le b$ and the same test
defined below, regardless of the subset chosen in $B$ or the
residual weight.
The start and finish have the same data $H$, a $k$-set avoiding
$B\cup N$. If $g(d,k)\le1$, as always when $b=0$, use just $H$.

Otherwise take all children $A\subseteq B$ with $|A|\ge2$.
The tail traversal at weight $k-|A|$ starts and ends at the
same data avoiding $N$. It exists by induction since
$k-|A|+2|N|\le t$. With $A$ attached denote these endpoint data by
$H_A$. Use the empty set as a start and finish symbol with
$H_\varnothing=H$, without a recursive visit there.

\paragraph{Three runs per transition.}
Choose $2b$ positions $C$ outside $B\cup N$ and assign distinct
$b$-subsets $D_A\subset C$ to all $A\subseteq B$.
There is room since $\binom{2b}b\ge2^b$ by Pascal's identity and
symmetry. For a transition from $A$ to $A'$ make two intermediate
$k$-sets $X,Y$ avoiding $N$. Require
\[
 X\cap B=A,\qquad Y\cap B=A',\qquad X\cap C=Y\cap C=D_A .
\]
Fill freely outside $B\cup C\cup N$. The bounds in~\eqref{eq:rec}
allow all these choices. As shown in Figure~\ref{fig:transition},
the first and last runs keep the current block fixed, and the
middle run keeps the code fixed. The exchanges stay inside the union
of their endpoints and preserve the intersection.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,thick]
\foreach \x/\a/\b in {0/H_A/A,4.15/X/A,8.3/Y/A',12.45/H_{A'}/A'}{
  \node (t\x) at (\x,1.4) {$\a$};
  \draw (\x-1,0) rectangle +(2,1);
  \draw (\x-1,.5)--(\x+1,.5);
  \node at (\x,.75) {$\b$};
}
\node at (0,.25) {free};
\node at (4.15,.25) {$D_A$};
\node at (8.3,.25) {$D_A$};
\node at (12.45,.25) {free};
\node[anchor=east] at (-1,.75) {$B$};
\node[anchor=east] at (-1,.25) {$C$};
\foreach \x/\r/\w in {0/0/A,4.15/1/D_A,8.3/2/A'}{
  \draw[->] (\x+1.08,.5) -- node[above] {$\r$} node[below] {fix $\w$} (\x+3.07,.5);
}
\draw[densely dashed] (0,-.1)--(0,-.54) node[below]{leave visit};
\draw[densely dashed] (12.45,-.1)--(12.45,-.54) node[below]{enter visit};
\node at (6.225,-.53) {The next block $N$ stays empty.};
\end{tikzpicture}
\caption{One transition at fixed depth. The outer states do
not prescribe a code on $C$. Each solid arrow is a run of
exchanges with the indicated restriction fixed. Change the marker
at each joint, keeping the data. Dashed lines indicate where the
recursive visits meet the transition, except at the empty symbol.}
\label{fig:transition}
\end{figure}

Number the three marker roles $0,1,2$ in the order of the runs.
Every marker records the role, the depth parity $i$, the residual
weight parity $k\bmod 2$, and a last bit. That bit is $|A|\bmod 2$
in role $0$, $|A'|\bmod 2$ in role $2$ and zero in role $1$.
This uses at most $3\cdot2^3=24$ positions. A singleton uses its
own depth and weight parities with role $0$ and last bit zero.

\begin{samepage}
Start at the empty symbol, visit each child once in any order and
return to the empty symbol. Switch markers at every joint.
A child starts and finishes with the opposite depth parity.
\end{samepage}

\begin{proof}[Proof of Lemma~\ref{lem:traversal}]
For a fixed marker, call both the data of one state and the data
union at a step carrying just that marker \emph{records}. Their
sizes are $k$ and $k+1$ respectively. If the restriction to $B$
gains one point, containment across children would force the same
tail to represent a state in one child and a step union in another.
We distinguish these from the marker and tail alone, using a single
test for all child weights.

Every record whose depth bit differs from $i$ comes from a child
and contains at least two points of $B$. Apply this observation at
a child, where the depth parity is $1-i$ and the first block is $N$.
If a record from that visit carries the parent's depth bit $i$, it
therefore contains at least two points of $N$. Each record from the parent's own runs
carries depth bit $i$ and avoids $N$.

Call a record \emph{local} if it has depth bit $i$ and uses fewer
than two points of $N$. By the preceding observations these are
exactly the records made at the current call, including a singleton.
A local record is a state if and only if its size modulo two equals
the marker's weight bit. The test needs neither the initial weight
nor any earlier block. It need not detect termination.
For a nonlocal record, remove $B$ and repeat the test on the common
tail with depth parity $1-i$.

Suppose now that the data $V$ of a state lie in a record $W$ of
the same marker, within a traversal of weight $k$. At most one
element is missing. Local and nonlocal records with the same marker
cannot interact, since their counts on $N$ differ by at least two.
For two nonlocal records, $V\cap B\subseteq W\cap B$. A strict
inclusion would force $|W|=k+1$ and $V\setminus B=W\setminus B$.
The common tail would pass the child's test as both a state and a
step union, an impossibility. Equal restrictions to $B$ reduce the question to
a single child.

For two local records, the role is the same. In role $0$ or $2$, the last
bit forces the two restrictions to $B$ to have the same size,
so they agree. Each child and the empty symbol have only one
outgoing and one incoming transition. In role $1$, both restrictions to
$C$ have size $b$ and therefore agree, identifying the entire
transition. In each case only a single run remains, already checked
above. Taking $W$ to be a state gives uniqueness, and taking it to
be a union gives the required exclusion. The switches satisfy the
same condition by uniqueness. Finally the child traversals alone
supply the sum in~\eqref{eq:rec}.
\end{proof}

\section{A lower bound that survives every split}\label{sec:count}

A fixed fractional loss at every depth would give too little.
We use two counts that split exactly when all subsets of $B$ are retained,
then pay for those of size less than two from a term proportional to $1/d$.
Write
\[
 B_d(k)=\binom dk\quad(d,k\ge0),\qquad
 J_d(k)=\binom{d-2}{k-1}\quad(0<k<d).
\]
For $k=0$ or $k\ge d$ set $J_d(k)=0$, except that $J_1(1)=1$. Put
\begin{equation}\label{eq:potential}
 \begin{gathered}
 Q=96h^4,\qquad D=(1+Q)h,\qquad M=(1+Q)2^D,\qquad
 \tau_d=16/h-Q/d,\\
 g(d,k)=\bigl(J_d(k)-\tau_d B_d(k)\bigr)/M .
 \end{gathered}
\end{equation}
At $d=0$ set $Q/d=0$.

\begin{lemma}\label{lem:count}
For every positive integer $h$, the function in~\eqref{eq:potential}
satisfies~\eqref{eq:rec}.
\end{lemma}
\begin{proof}
Write $b=\lfloor d/h\rfloor$ and $t=d-b$.
Since $J_d(k)\le B_d(k)\le2^d$, the inequality $g(d,k)>1$
requires $d>D$ and $k\le d$. In particular $b\ge1+Q$,
$bh\le d\le 2bh$, and $\tau_d\ge 15/h$.
Now
\begin{equation}\label{eq:ratio}
 \frac{J_d(k)}{B_d(k)}=\frac{k(d-k)}{d(d-1)}>\frac{15}h.
\end{equation}
Bounding either factor of the numerator by $d$ yields $2b\le k$
and $k+4b\le d$. These bounds also give $\tau_t\ge0$,
since $t\ge 5b$ and $Qh\le d$.

Summing over all subsets of $B$ gives
\begin{equation}\label{eq:split}
 \sum_{A\subseteq B} M g(t,k-|A|)=J_d(k)-\tau_t B_d(k).
\end{equation}
Indeed, expand the two binomial coefficients separately by Pascal's
identity, splitting once for each position of $B$.
The omitted terms for $|A|<2$ cost at most
$W=B_t(k)+b B_t(k-1)$, since $J_t(j)\le B_t(j)$ and $\tau_t\ge0$.
Comparing with the terms of size two gives
\begin{equation}\label{eq:small-prefix}
 b W\le24h^2 B_d(k).
\end{equation}
In detail, $B_t(j)\le2h B_t(j-1)$ for $j=k,k-1$, by
$j\ge b$ and $t\le2hb$. Thus $bW\le
b(4h^2+2hb)B_t(k-2)\le6h^2 b^2 B_t(k-2)$.
Use $b^2\le4\binom b2$ and
$\binom b2 B_t(k-2)\le B_d(k)$.
Finally
\[
 \tau_d-\tau_t=\frac{Qb}{dt}\ge\frac{24h^2}{b}
\]
by $t\le d\le 2hb$. Subtraction in~\eqref{eq:split} proves the
required recurrence.
\end{proof}

\paragraph{Closing an initial segment of a path.}
Given $m$ lower vertices of a path, take $a=\lfloor n/2\rfloor$
for any $3\le n\le 2m+1$. For three fresh points $u,v,w$, append
one point to each set as follows, where $S u$ means $S\cup\{u\}$.
\begin{equation}\label{eq:fold}
 S_0u,\ldots,S_{a-1}u,\quad S_{a-1}v,\ldots,S_0v,\quad
 \text{and, if $n$ is odd, } S_0w .
\end{equation}
Read cyclically. Within a copy the path condition applies. At a
change of copy the data coincide, so only the indicated sets fit
the union. This includes $a=1$ for $n=3$.

\begin{proof}[Proof of Theorem~\ref{thm:dense}]
Fix $p=\delta/2$ and take an integer $h>32/p^2$.
Use $d'=d-27$ data points at weight $j=k-2$.
For all sufficiently large $d$ both $j$ and $d'-j$ are at least
$pd$. Thus $j+2\lfloor d'/h\rfloor\le d'$. The ratio identity
in~\eqref{eq:ratio} gives $J_{d'}(j)/B_{d'}(j)\ge p^2$ and
$\tau_{d'}\le p^2/2$. Lemmas~\ref{lem:traversal} and~\ref{lem:count}
give a path of weight $j+1$ on $d'+24$ positions with $m$ lower vertices, where
\[
 m\ \ge\ \frac{p^2}{2M}B_{d'}(j)\ \ge\ \frac{p^2}{2M}p^{27}B_d(k).
\]
The last inequality removes $27$ specified positions,
two chosen and $25$ unchosen. Each removal retains at least a fraction
$p$ by the ratios of consecutive binomial coefficients, since both
remaining counts are at least $pd$ and the denominator is at most $d$.
Apply~\eqref{eq:fold} to recover $d$ positions and weight $k$.
Deleting the closing upper vertex gives a path. To absorb rounding,
the lower level has at least $d$ vertices whenever $0<k<d$, by
Pascal's identity and monotonicity in the ground set. Hence the
integer part of the displayed lower bound still supplies half the
claimed fraction for large $d$.
\end{proof}

\section{Disjointness and odd graphs}\label{sec:odd}

\begin{proof}[The order of $w(s)$ in Theorem~\ref{thm:ning}]
For $w(s)$ take alternating paths with the $s$-sets at both ends.
Trimming end vertices on the other side leaves the count unchanged. At $d=2s,k=s$, replace each upper vertex
of the path by its complement. This is the conversion in
\cite[Lemma~3.2]{ning}. The complements are distinct $(s-1)$-sets
and the cross-disjoint pairs are precisely the consecutive pairs.
Thus for some $a>0$ and all $s$ above a fixed threshold,
\[
 a\binom{2s}s\le w(s)\le\binom{2s}s.
\]
The upper bound counts the available $s$-sets.
The central binomial coefficient at least doubles at every increment
of $s$, by the ratio $2(2s+1)/(s+1)$. This proves the existence of
a constant shift. We next give explicit values.
\end{proof}

\subsection{A numerical shift}

Near density $1/2$, subsets of $B$ of size zero or one are
exponentially rare. We combine their contributions using Pascal's
identity to obtain smaller explicit shifts.

\begin{lemma}\label{lem:central}
Take $h=9$ in~\eqref{eq:rec} and replace the parameters
in~\eqref{eq:potential} by
\[
 \tau_d=\frac{499}{2000}-\frac1{4d},\qquad M=2^{198},
 \qquad g(d,k)=\frac{J_d(k)-\tau_d B_d(k)}M
\]
with $\tau_0=499/2000$. Then~\eqref{eq:rec} holds.
\end{lemma}
\begin{proof}
If $g(d,k)>1$, then $d\ge198$ since the numerator is at most
$2^{d+1}$. Write $b=\lfloor d/9\rfloor$ and $t=d-b$.
Here $b\ge22$, $d\le10b$, and $J_d(k)/B_d(k)>\tau_d\ge1241/5000$.
Consequently $4d/9\le k\le5d/9$. Indeed, outside this interval the
ratio in~\eqref{eq:ratio} is at most $(20/81)d/(d-1)<1241/5000$.
This gives the two room conditions of~\eqref{eq:rec}.

In~\eqref{eq:split} the omitted weight is again at most
$W=B_t(k)+b B_t(k-1)$ because $\tau_t\ge0$. For $j=k,k-1$ each
step from $B_{d-1}(j)$ down to $B_t(j)$ costs a factor at most
$14/25$, since $B_{u-1}(j)/B_u(j)=1-j/u$ and $j\ge11(d-1)/25$.
The two starting coefficients sum to $B_d(k)$ by Pascal's identity.
Thus
\begin{equation}\label{eq:exponential}
 W\le b(14/25)^{b-1}B_d(k)\le\frac{B_d(k)}{400b}
 \le(\tau_d-\tau_t)B_d(k).
\end{equation}
The middle inequality holds at $b=22$ and persists because
$b^2(14/25)^{b-1}$ decreases thereafter. The last uses
$\tau_d-\tau_t=b/(4dt)$. Thus the same subtraction proves the claim.
\end{proof}

\begin{proof}[The explicit shifts in Theorem~\ref{thm:ning}]
For $s\ge127$ use $d=2s-27$, $j=s-2$, so $2j=d+23$.
Since $d\ge227$,
\[
 \frac{J_d(j)}{B_d(j)}-\tau_d
 =\frac{d^2-23^2}{4d(d-1)}-\tau_d
 =\frac1{2000}+\frac{2d-530}{4d(d-1)}\ge 2^{-13}.
\]
Thus $g(d,j)\ge2^{-211}B_d(j)$. As $j+2\lfloor d/9\rfloor\le d$,
apply Lemmas~\ref{lem:traversal} and~\ref{lem:central}.
Write $U_s=\binom{2s}s$. The same $27$ removals as in the proof
of Theorem~\ref{thm:dense} give $B_d(j)\ge p^{27}U_s$ whenever
$0<p\le(s-25)/(2s)$, since $d-j=s-25$. By~\eqref{eq:fold}, for
each positive integer $a$ satisfying
\begin{equation}\label{eq:central}
 a\le 2^{-211}p^{27}U_s,\qquad 0<p\le\frac{s-25}{2s},
\end{equation}
we obtain an induced cycle on levels $s,s+1$ of $[2s]$ for every
lower count $3\le n\le 2a+1$. Cutting the longest of these cycles
and taking complements gives $w(s)\ge 2a+1$.

Take $s=k+c$ and $a=U_k$. This allows $k=0$ since $2U_0+1=3$.
Choosing half of each of two disjoint blocks gives $U_{k+c}\ge U_k U_c$.

\begin{samepage}
For $c\ge127$, $U_c\ge U_{127}\ge 2^{247}$ by
$4^m<mU_m$ at $m=127$. This inequality for $m\ge4$
follows by induction from $4^4<4U_4$ and the central ratio.
Use~\eqref{eq:central} with $p=2/5$, since $2^{247-211}(2/5)^{27}\ge1$.\par
\end{samepage}

For $k\ge500$ each successive central ratio is at least $999/250$.
If $c\ge120$, then $s\ge620$, so $p=479/1000$ is admissible.
Now $U_s\ge (999/250)^{120}U_k$, and
$(999/250)^{120}(479/1000)^{27}\ge2^{211}$
gives~\eqref{eq:central} again.
\end{proof}

Section~\ref{sec:covers} completes Theorem~\ref{thm:ning} by proving~\eqref{eq:cc}.

\begin{corollary}\label{cor:odd}
For an absolute $b_0>0$ and all sufficiently large $r$, the odd
graph $KG(2r+1,r)$ contains induced cycles of every even length
from $6$ to $b_0\binom{2r+1}r$.
\end{corollary}
\begin{proof}
This graph joins disjoint $r$-sets of $[2r+1]$.
Apply the same complementation to a cycle with $s=r-1$. Add a
common fresh point to the left sets and two other common fresh
points to the right sets. This preserves all cross-disjointness
and prevents any same-side edge. The order comparison
$\binom{2r+1}r\le8\binom{2r-2}{r-1}$ follows by Pascal's identity
and the same central ratio, which is at most four.
\end{proof}

\section{Crowns in the Boolean lattice}\label{sec:crowns}

Allow the sizes of all sets to vary. For $n\ge3$, call two lists
of subsets $S_i,T_j$ of $[t]$ a crown if, with cyclic indices,
\begin{equation}\label{eq:incidence}
 S_i\subseteq T_j\quad\Longleftrightarrow\quad i\in\{j,j+1\}.
\end{equation}
Write $t_*(n)$ for the least possible $t$. The singletons and
their consecutive unions give $t_*(n)\le n$.
This is the $2$-dimension of a height-two
crown, since the other comparisons are impossible as we now show.
Trotter~\cite[\S8, p.~269]{trotter} surveys work of Stahl and
Schumacher on this minimum, including corrections to an earlier formula.

\begin{proposition}[Two antichains and a joint bound]\label{prop:sperner}
For any crown as in~\eqref{eq:incidence},
\begin{equation}\label{eq:sperner}
 n\le \binom{t}{\lfloor t/2\rfloor},\qquad
 2n\le\binom{t+1}{\lfloor(t+1)/2\rfloor}.
\end{equation}
\end{proposition}
\begin{proof}
By~\eqref{eq:incidence}, $S_j\cup S_{j+1}$ contains no third $S_i$, the cover-free
condition for each edge of the cycle~\cite[Def.~4.1]{pm}.
If $S_i\subseteq S_h$, then $T_h$ and $T_{h-1}$ both contain $S_i$.
Since $n\ge3$, this forces $i=h$. The same argument on neighbourhoods
shows that the $T_j$ also form an antichain.
Moreover, $T_j\subseteq S_i$ would put both $S_j,S_{j+1}$ in $S_i$,
which is impossible. Adjoin a new element to every $S_i$ alone.
The resulting $2n$ sets form a single antichain on $t+1$ positions.
Apply Sperner's theorem~\cite[Thm.~2.2]{pm} to the original left
family and to the enlarged family.
\end{proof}

\subsection{Counting chains through a crown}

The two antichains compete for the same maximal chains. This gives
a sharper obstruction, even with unrestricted set sizes.
We use the random-chain approach to comparable pairs of Noel,
Scott and Sudakov~\cite[Lemma~2.2 and \S3]{nss}, keeping both
conditional counts at each incidence. For the connection with
Kleitman's supersaturation theorem see also~\cite[Thm.~3.1]{nss}.

\begin{proposition}[Chain bound]\label{prop:chain}
For every crown satisfying~\eqref{eq:incidence} on $t$ points, $n\ge3$,
\begin{equation}\label{eq:chain}
 n\le\frac{\lceil t/2\rceil}{t-1}\binom t{\lfloor t/2\rfloor}.
 \qquad
 \text{At levels $k,k+1$,}\quad n\le\frac{t-k}{t-1}\binom tk .
\end{equation}
Thus if $k/t\to p$ as $t\to\infty$, the upper limit of the fraction
of the lower level visited by such cycles is at most $1-p$.
\end{proposition}
\begin{proof}
Every lower set is nonempty and every upper set is proper by
incomparability within each side. All incidences are strict,
so $t\ge3$. Take the chain of initial segments of a uniformly
random permutation. Write $p_U=1/\binom t{|U|}$ for the probability
of hitting $U$ and $p_{ST}$ for that of hitting both $S$ and $T$.
For an incidence $S\subsetneq T$,
\[
 |T|p_{ST}\le p_T,\qquad (t-|S|)p_{ST}\le p_S.
\]
Indeed, relabelling within $T$ gives equally many permutations
hitting $T$ and each of its $\binom{|T|}{|S|}\ge |T|$ subsets of
size $|S|$. These events are disjoint. Reverse the order and
take complements for the second bound.

Add the two inequalities to get $(t+1)p_{ST}\le p_S+p_T$.
A chain hits at most one set on each side, and a double hit
requires an incidence. Since each set has two neighbours,
\begin{equation}\label{eq:hit}
 1\ge\sum_U p_U-\sum_{S\subsetneq T}p_{ST}
 \ge\frac{t-1}{t+1}\sum_U p_U ,
\end{equation}
where $U$ runs over the $2n$ sets. Group them in diagonal pairs
$S_i,T_i$. At levels $k,k+1$ each pair contributes
\[
 \binom tk^{-1}+\binom t{k+1}^{-1}
 =\frac{t+1}{(t-k)\binom tk}
\]
to the last sum before multiplication by $(t-1)/(t+1)$.
Without prescribed levels the two sizes are still distinct.
Binomial symmetry and unimodality give at least the same contribution
with $k=\lfloor t/2\rfloor$, since these two levels are largest.
Substitute in~\eqref{eq:hit}. The fraction bound follows on dividing
by $\binom tk$.
\end{proof}

\begin{corollary}\label{cor:overhead}
Every crown on $t$ points with $n\ge3$ satisfies
\begin{equation}\label{eq:overhead}
 t-\log_2 n-\tfrac12\log_2\log_2 n
 \ \ge\ \tfrac12\log_2(2\pi)-\tfrac32\log_2\left(1+\frac2{t-1}\right).
\end{equation}
In particular the lower limit of the left side for $t=t_*(n)$
is at least $\tfrac12\log_2(2\pi)$.
\end{corollary}
\begin{proof}
For $m\ge1$, Stirling's ratio
$m!/(\sqrt{2m}\,(m/e)^m)$ is nonincreasing with limit $\sqrt\pi$.
Comparing it at $2m$ and $m$ gives $\binom{2m}m\le 4^m/\sqrt{\pi m}$.
For $t=2m+1$, Pascal's identity gives at most twice this bound
for $\binom tm$. Thus with $m=\lfloor t/2\rfloor$ the first
bound in~\eqref{eq:chain} yields
\[
 n\le\frac{t+1}{2(t-1)}\frac{2^t}{\sqrt{\pi m}} .
\]
Use $2m\ge t-1$ and $\log_2 n\le t+1$
from~\eqref{eq:sperner}. Taking logarithms gives~\eqref{eq:overhead},
and $t_*(n)\to\infty$ gives the limit bound.
\end{proof}

\subsection{The size of the least embedding}

\begin{corollary}\label{cor:dimension}
As $n\to\infty$,
\begin{equation}\label{eq:dimension}
 t_*(n)=\log_2 n+\tfrac12\log_2\log_2 n+O(1).
\end{equation}
\end{corollary}
\begin{proof}
Corollary~\ref{cor:overhead} gives the lower bound. For the upper
bound take $t=\lceil(\log n+\tfrac12\log\log n+B)/\log 2\rceil$
with natural logarithms. By Stirling's bounds there is $a>0$ with
$\binom{t}{\lfloor t/2\rfloor}\ge a2^t/\sqrt{t}$ for all large $t$.
For any fixed $B$, eventually $t\le(2/\log 2+1)\log n$. Thus
\[
 c_{1/4}\binom{t}{\lfloor t/2\rfloor}
 \ \ge\ \frac{c_{1/4}a e^B n}{\sqrt{2/\log 2+1}} .
\]
Choose $B$ large enough for this to exceed $n$. Apply
Theorem~\ref{thm:dense} at $k=\lfloor t/2\rfloor$ to realize
exactly $n$ lower sets. Conversion to binary logarithms changes
the expression by a bounded amount.
\end{proof}

\section{Passing between clique covers and crowns}\label{sec:covers}

For any finite simple graph $G$, covering the edges of $\overline G$
with $t$ cliques amounts to choosing labels $A_v\subseteq[t]$ with
\begin{equation}\label{eq:cliques}
 A_v\cap A_w=\varnothing\quad\Longleftrightarrow\quad
 vw\in E(G)\qquad(v\ne w).
\end{equation}
Give each vertex the indices of the cliques containing it. Conversely,
each index gives a clique, possibly empty, of the complement
\cite[p.~108, (3) and Thm.~3]{egp}.

\begin{proposition}\label{prop:compare}
For every $n\ge3$,
\[
 t_*(n)\ \le\ \operatorname{cc}(\overline{C_{2n}})\
 \le\ t_*(n)+2 .
\]
\end{proposition}
\begin{proof}
On the even vertices of $C_{2n}$ take the labels of~\eqref{eq:cliques}
as $S_i$, and on the odd vertices take the complements of the labels
as $T_j$. Equation~\eqref{eq:incidence} follows.
For the reverse direction, assign $S_i$ and $[t]\setminus T_j$
to the two sides. Add a common point on each side, different for
the two sides, to rule out disjointness within a side.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:ning}]
Take consecutive labels from $C_{2N}$ for $P_N$. For $C_N$, close
$P_{N-1}$ at cost two, as in the bound of de Caen, Gregory and
Pullman quoted in~\cite[(8)]{ning}. Keep both endpoints unchanged.
Introduce two fresh coordinates. Give the internal
vertices one fresh coordinate each, alternating along the path.
Add a new vertex carrying just the two fresh coordinates.
As Figure~\ref{fig:close} shows, consecutive vertices stay disjoint
while the new vertex meets every internal vertex. Thus the only
new disjoint pairs join the new vertex to the two endpoints.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,line width=.55pt]
\foreach \x/\n in {0/0,2/1,4/2,6/3,8/4,10/5}{
 \node[draw,rounded corners=2pt,minimum width=1.5cm,minimum height=.75cm] (v\n) at (\x,0) {};
}
\foreach \x/\lab in {0/A_0,2/{A_1u},4/{A_2v},6/{A_3u},8/{A_4v},10/A_5}
 \node at (\x,0) {$\lab$};
\foreach \x/\y in {0/1,1/2,2/3,3/4,4/5}
 \draw (v\x)--(v\y);
\node[draw,rounded corners=2pt,minimum width=1.55cm,minimum height=.75cm] (q) at (5,1.5) {$\{u,v\}$};
\draw (v0.north) to[out=80,in=180] (q.west);
\draw (q.east) to[out=0,in=100] (v5.north);
\end{tikzpicture}
\caption{Closing a six-vertex path. A line means disjointness.
Here $A_i u$ adds the fresh point $u$ to $A_i$. The internal
vertices use $u,v$ alternately so no path edge is lost.}
\label{fig:close}
\end{figure}

Consequently $t_*(N)+4$ coordinates suffice for either graph.
Conversely let $m=\lfloor N/2\rfloor$ and restrict the labels for
either graph to the path on the first $2m-1$ vertices. Closing it
costs two coordinates, so
\[
 t_*(m)-2 \le \operatorname{cc}(\overline{G_N}) \le t_*(N)+4
 \qquad(N\ge6).
\]
By~\eqref{eq:dimension}, $t_*(n)=\log_2 n+\tfrac12\log_2\log_2 n+O(1)$.
For $N\ge18$, $N\le3m$ and $\log N\le 2\log m$.
These bounds give~\eqref{eq:cc} and the stated limits.
\end{proof}

\section{Uniform cycles from path samples}\label{sec:cycles}

The three edges in path order are $10,00,01$. We list probabilities
as $(z,x,y)$, giving the central mass first, then the two pendant masses.
For $t$ independent samples the two observers see binary words $u,v$
of length $t$. Their law $Q_t$ on the full set of word pairs is
\[
 Q_t(u,v)=\prod_{r=1}^t P(u_r,v_r),\qquad
 (P(00),P(10),P(01),P(11))=(z,x,y,0).
\]
A left mark (a one in $u$) must fall in a right hole (a zero in $v$)
for a pair to have positive mass. This is also sufficient, since
$z,x,y>0$.

Fix $n\ge3$. The goal is to keep $n$ distinct words $L_i$ on the left
and $n$ distinct words $R_j$ on the right so that the conditional law is
uniform on the pairs $(L_j,R_j),(L_{j+1},R_j)$, indices modulo $n$.
These are the edges of a single cycle, traversed in the order
$L_0,R_0,L_1,R_1,\ldots,L_{n-1},R_{n-1},L_0$.
We call the pairs $(L_i,R_i)$ the diagonal edges.

The labels may be chosen with knowledge of $P$. Each observer keeps
or rejects the entire word, without decoding it to another alphabet.
Each test uses only the observer's word and independent private
randomness. A pair of words survives if both tests accept.
Write $s_*(n)$ for the supremum of the success probability over
all sample counts, labels and tests. We will see that $t_*(n)$
is exactly the smallest number of samples permitting positive success.
A one-mark construction in Appendix~\ref{sec:blocks} works at $t=n$.
For $128$ edges the minimum can be determined exactly.

\begin{theorem}[A cycle with 128 edges]\label{thm:nine}
For every positive law on the three edges, $t_*(64)=9$.
Deterministic tests with nine samples attain $128x^4y^4z$.
If $x=y\ge z$, this probability equals $s_*(64)$.
As a running example take the golden-ratio law
\begin{equation}\label{eq:law}
 \ph=\frac{1+\sqrt 5}{2},\qquad
 \starP=(\ph^{-3},\ph^{-2},\ph^{-2}).
\end{equation}
Its global optimum is $128\ph^{-19}\approx 1.36913\%$.
\end{theorem}

Write $S_i$ for the marks of $L_i$ and $T_j$ for the holes of $R_j$.
If the observers accept $L_i,R_j$ with probabilities $\alpha_i,\beta_j$,
the probability of drawing that pair and keeping it is
$Q_t(L_i,R_j)\alpha_i\beta_j$. For positive success this product
must be nonzero on every diagonal edge. Hence $\alpha_i>0$ and
$\beta_i>0$ for each $i$. Consequently every pair of listed
words with $Q_t(L_i,R_j)>0$ survives with positive probability.
Thus the prescribed support forces~\eqref{eq:incidence}, even if
we impose no conditions on pairs involving unlisted words.

\begin{proposition}[Scaling a fixed crown]\label{prop:scale}
For $n\ge3$, two lists of distinct words admit positive success
exactly when~\eqref{eq:incidence} holds. In that case put
\[
 a_i=(x/z)^{|S_i|},\qquad b_j=(y/z)^{t-|T_j|}.
\]
The optimal probability for these lists is
\begin{equation}\label{eq:scaled}
 2n z^t\min_i a_i\min_j b_j.
\end{equation}
\end{proposition}
\begin{proof}
The preceding observation proves necessity. Before testing,
each cycle edge $(L_i,R_j)$ has mass $z^t a_i b_j$.
Reject all unlisted words. Accept $L_i$ with probability
$(\min_\ell a_\ell)/a_i$ and $R_j$ with probability
$(\min_\ell b_\ell)/b_j$.
This gives~\eqref{eq:scaled}. Conversely, multiply $a_i,b_j$ by the
respective acceptance probabilities. For positive uniform success,
the products of the resulting factors agree on all cycle edges and
are positive. The two edges at $R_j$ force equality of successive
left factors, hence all left factors are equal. The same holds on
the right. Each common factor is bounded by its side's minimum.
\end{proof}

In particular $t_*(n)$ depends only on the incidence problem.
When $|S_i|=a$ and $t-|T_j|=b$ throughout a crown, every listed
edge has $a$ entries $10$, $b$ entries $01$ and $t-a-b$ entries $00$.
Accepting just the listed words then attains
\begin{equation}\label{eq:flat}
 2n x^a y^b z^{t-a-b}.
\end{equation}
The antichain argument guarantees distinct labels on each side.
Theorem~\ref{thm:dense} makes $t-a-b=1$ possible for a whole
interval of densities. We first show how to achieve this minimum
in a small exact example.

\begin{proof}[Proof of Theorem~\ref{thm:nine}]
For $t\le8$ the second binomial in~\eqref{eq:sperner} is strictly less than
$128$. For the matching construction, encode a subset of
$\{0,\dots,8\}$ as the sum of $2^i$ over its elements. The seeds are
\[
 (15,29,89,90,216,156,396,424,184,58,57,281,282,278,277,308).
\]
Let $g$ shift positions $0,\ldots,7$ by two modulo eight and fix
position eight. For $0\le h<4$, $0\le i<16$ take $S_{16h+i}$ to
be the image under $g^h$ of the set encoded by seed $i$, numbering from zero.
Put $T_j=S_j\cup S_{j+1}$. The following finite check is included
to make the certificate reproducible. Write $u_i$ for the mask of
$S_i$ and $v_j$ for the bitwise OR of $u_j,u_{j+1}$. Count the set
bits of each $u_i$ and $v_j$, obtaining four and five respectively.
For each of the $4096$ pairs, bitwise AND of $u_i$ with $v_j$
equals $u_i$ exactly for $i=j,j+1$ modulo $64$. These checks are
also performed by the Lean kernel. Thus~\eqref{eq:flat} gives the
claimed success.

For any $n\ge3$, each diagonal edge must retain mass $s/(2n)$
when success is $s>0$. Since $S_i\subsetneq T_i$, the edge has at
least one $00$. Thus $x=y\ge z$ implies $s\le 2nzx^{t-1}$.
At $n=64$ we have $t\ge9$, so $s\le128zx^8$.
Substitute~\eqref{eq:law} for $\starP$.
\end{proof}

\section{Sharp success probabilities}\label{sec:rates}

Two effects determine the success probability. The density of marks
controls how many labels fit in one level. It also sets the relative
counts of $10$ and $01$ in the mass of a surviving edge. We first balance these effects
with the sample count free, then keep the count within a given budget.

Write $\ell=\log n$, $\lambda=\log \ell$, using natural logarithms, and set
\[
 H(p)=-p\log p-(1-p)\log(1-p),\qquad
 \omega(p)=p\log x+(1-p)\log y,\qquad f(p)=1+\frac{\omega(p)}{H(p)}
\]
for $0<p<1$. Define
\[
 Z(r)=x^r+y^r,\qquad p_r=\frac{x^r}{Z(r)},\qquad Z(\rho)=1 .
\]
There is a unique $\rho\in(0,1)$, since $Z$ decreases continuously
from $2$ to $1-z$ on $[0,1]$.

\begin{theorem}[Sample count and success]\label{thm:rates}
For each fixed positive path law, as $n\to\infty$,
\begin{align}
 t_*(n)&=\frac{\ell+\tfrac12 \lambda}{\log 2}+O(1), \label{eq:sample}\\
 s_*(n)&=\Theta\!\left(n^{1-1/\rho}\ell^{-1/(2\rho)}\right).
   \label{eq:success}
\end{align}
Deterministic tests attain the lower bound in~\eqref{eq:success}.
In particular, $\lim_{n\to\infty}\log s_*(n)/\log n=1-1/\rho$.
When $x=y$ the exponent is $1+\log x/\log 2$, giving
$1-2\log\ph/\log 2$ for~\eqref{eq:law}.
\end{theorem}

\subsection{Packing labels and bounding one edge}

The same square-root factor in a binomial coefficient enters both
directions. We need the lower estimate uniformly, since the density
will vary with the budget.

\begin{lemma}[Binomial estimates]\label{lem:atoms}
For each fixed $0<p<1$ and integers $a,b\ge0$, $d=a+b>0$,
\[
 \log\binom da+a\log p+b\log(1-p)\le C_p-\tfrac12\log d.
\]
For $p\in[\epsilon,1-\epsilon]$ with $\epsilon>0$ fixed,
$k=\lfloor tp\rfloor$ and all sufficiently large $t$,
\[
 \log\binom tk\ge tH(p)-\tfrac12\log t-C'_\epsilon .
\]
\end{lemma}
\begin{proof}
Stirling's bounds give $\log j!=(j+\tfrac12)\log j-j+O(1)$ for $j\ge1$.
Apply the lower bound to $(a+1)!$ and subtract $\log(a+1)$ to obtain
$\log a!\ge(a+\tfrac12)\log(a+\tfrac12)-a-O(1)$, also at $a=0$.
Do the same for $b$. Use $v\log(w/v)\le w-v$ with
$(v,w)=(a+\tfrac12,dp),(b+\tfrac12,d(1-p))$.
The coefficient of $\log d$ is then $(d+\tfrac12)-(d+1)=-\tfrac12$,
with $-\tfrac12\log(p(1-p))$ absorbed into $C_p$.

For the second estimate pair $j=k,t-k$ with $v=tp,t(1-p)$,
respectively. For $t\epsilon\ge 1$ we have $v\ge1$ and
$1\le j\le v+1$, so $j\log(j/v)\le2$ by $\log u\le u-1$.
Use $\log j\le\log t$ in the half-log terms for the denominators.
The two rounding errors cost at most $-\log p-\log(1-p)$,
bounded by $-2\log\epsilon$.
\end{proof}

\begin{lemma}[Packing at a prescribed density]\label{lem:compact}
Fix $0<\epsilon<1/2$. There are constants $A,T$ depending only
on $\epsilon$ such that, for $t\ge T$, $p\in[\epsilon,1-\epsilon]$
and $n\ge3$, deterministic selection with $k=\lfloor tp\rfloor$ marks on the left and $k+1$
holes on the right is possible whenever
\begin{equation}\label{eq:packed}
 tH(p)\ge \ell+\tfrac12\log t+A .
\end{equation}
The success probability is $s=2n x^k y^{t-k-1}z$, so
$\log s=\ell+t \omega(p)+O(1)$ uniformly, with the error depending only
on the law.
\end{lemma}
\begin{proof}
For $t\epsilon\ge2$, the density $k/t$ lies in
$[\epsilon/2,1-\epsilon/2]$. Let $u$ be the positive fraction
provided by Theorem~\ref{thm:dense} on this interval.
Take $A=C'_\epsilon-\log u$ in Lemma~\ref{lem:atoms}.
Then $n\le u\binom tk$. Accept exactly the labels of the resulting
cycle. Each edge has $k$ letters $10$, $t-k-1$ letters $01$
and one $00$. Both $k$ and $t-k-1$ differ by at most one from
$tp$ and $t(1-p)$, respectively.
\end{proof}

\begin{lemma}[A diagonal edge]\label{lem:orders}
For any tests and labels achieving $s>0$ with $t$ samples,
some diagonal edge has $a$ entries $10$ and $b$ entries $01$ with
\begin{equation}\label{eq:witness}
 d=a+b<t,\qquad \binom da\ge\lfloor n/2\rfloor,\qquad
 s\le 2n x^a y^b z^{t-d}.
\end{equation}
\end{lemma}
\begin{proof}
We use the permutation proof~\cite[Thm.~3.1.2]{bollobasbook} of
the Bollob\'as set-pairs inequality~\cite[p.~448]{bollobas}.
Choose $J=\{2j:0\le j<\lfloor n/2\rfloor\}$. No two of its indices
are consecutive, even across the closing edge.
Write $B_i=[t]\setminus T_i$. For a uniformly random permutation
of the positions let $E_i$ be the event that every member of
$S_i$ precedes every member of $B_i$. For distinct $i,j\in J$,
both $S_i\cap B_j$ and $S_j\cap B_i$ are nonempty
by~\eqref{eq:incidence}. The events would order a pair of elements
from these intersections in opposite ways, so they are disjoint.

Choose $i$ minimizing $\Pr(E_i)$ over all $n$ indices. This minimum
is at most the average over $J$, hence at most $1/|J|$. Put
$a=|S_i|$, $b=|B_i|$ and $d=a+b$. Since $S_i\cap B_i=\varnothing$,
we have $\Pr(E_i)\ge1/\binom da$. Indeed, the possible sets of the
first $a$ elements of $S_i\cup B_i$ cover all permutations and have
equal probabilities by relabelling within that union.
Strict inclusion $S_i\subsetneq T_i$ gives $d<t$. The tests can
only reduce the mass of this edge, which must end at $s/(2n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
Equation~\eqref{eq:sample} is Corollary~\ref{cor:dimension}
in natural logarithms, by the identification of the two minima
in Section~\ref{sec:cycles}.

For any fixed $p\in(0,1)$, take
$t=\lceil(\ell+\lambda/2+B)/H(p)\rceil$. For any fixed $B$, eventually
$t\le(2/H(p)+1)\ell$. Thus $\log t\le \lambda+\log(2/H(p)+1)$, and a
sufficiently large fixed $B$ gives~\eqref{eq:packed}. We obtain
\begin{equation}\label{eq:achieve}
 tH(p)=\ell+\tfrac12 \lambda+O_p(1),\qquad \log s=\ell+t \omega(p)+O(1).
\end{equation}
For~\eqref{eq:success} use $p=p_\rho$
and the identity
\[
 H(p_r)+r \omega(p_r)=\log Z(r),
\]
which follows by taking logarithms of $p_r$ and $1-p_r$.
At $r=\rho$ the right side vanishes, giving the desired lower bound.

For the converse let $a,b,d$ be as in Lemma~\ref{lem:orders}.
Since $\binom da\le 2^d$, we have $\ell-\log3\le d\log2$ and
$\log d\ge \lambda-\log(2\log 2)$ for $n\ge9$. Lemma~\ref{lem:atoms}
therefore gives, at every fixed $p\in(0,1)$,
\begin{equation}\label{eq:converse}
 a\log p+b\log(1-p)\le -\ell-\tfrac12\lambda+O_p(1).
\end{equation}
For
$0<r\le\rho$ take $p=p_r$. Since $\log Z(r)\ge0$ and $z<1$,
the mass bound in~\eqref{eq:witness} gives
\begin{equation}\label{eq:tilt-upper}
 r\log s\le r\ell-\ell-\tfrac12 \lambda+t\log Z(r)+O(1).
\end{equation}
At $r=\rho$ this is independent of $t$, giving~\eqref{eq:success}.
The limit follows since $\lambda/\ell\to0$. If $x=y$, then $p_\rho=1/2$
and $f(1/2)=1+\log x/\log 2$, which gives the stated specialization.
\end{proof}

\subsection{Moving the density under a sample cap}

Write $s_{\le t}(n)$ for the supremum of success probabilities
using at most $t$ samples. The term $t\log Z(r)$
in~\eqref{eq:tilt-upper} suggests how a change in the budget can
affect success. The next theorem shows that the bound is sharp
throughout a window of integer budgets.

\begin{theorem}[A window of sample budgets]\label{thm:window}
Fix $0<r\le\rho$ with $p_r\ne1/2$, and $M>0$. Uniformly over
all integers $t\ge0$ satisfying $(\ell-tH(p_r))^2\le Mt$, we have
\begin{equation}\label{eq:window}
 s_{\le t}(n)=\Theta\!\left(
    n^{1-1/r}\ell^{-1/(2r)}Z(r)^{t/r}\right).
\end{equation}
The constants may depend on the law, $r$ and $M$.
Deterministic tests using exactly $t$ samples attain the lower bound.
\end{theorem}
\begin{proof}
The upper bound follows from~\eqref{eq:tilt-upper}, as $\log Z(r)\ge0$.
Write $p=p_r$, $h=H(p)$ and $\Delta=\log(1-p)-\log p\ne0$.
With $B$ a constant to be fixed, choose the density $q$ by
\begin{equation}\label{eq:shift}
 E=\ell-th+\tfrac12 \lambda+B,\qquad q=p+\frac{E}{t\Delta}.
\end{equation}
We choose $q$ to change $tH$ by about $E$, which may have either
sign. Write $D=tH(p)+E-tH(q)$ for the error. As
Figure~\ref{fig:window} illustrates, the change in $rt\,\omega$ is
exactly $-E$. It remains to bound $D$ uniformly.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\node[anchor=east] at (-1.6,0) {Entropy};
\node[anchor=east] at (-1.6,-1.02) {Log mass term};
\node at (0,0) {$tH(p)$};
\node at (0,-1.02) {$rt\,\omega(p)$};
\node at (6.1,0) {$tH(q)$};
\node at (6.1,-1.02) {$rt\,\omega(q)$};
\draw[->,thick] (1,0) -- node[above] {$+E-D$} (5.1,0);
\draw[->,thick] (1,-1.02) -- node[above] {$-E$} (5.1,-1.02);
\end{tikzpicture}
\caption{Changing density from $p=p_r$ to $q$ at fixed $t$.
The arrows give additive changes. The two $E$ terms cancel,
leaving the loss $D=tH(p)+E-tH(q)$.}\label{fig:window}
\end{figure}

We check uniformity before choosing $B$. Put $v=\ell-th$.
From $(hv\pm M)^2\ge0$ and $v^2\le Mt$ we get
$2h|v|\le th^2+M$. Thus for large $n$,
$\ell/(3h)\le t\le 4\ell/h$. For any fixed $B$ we have
$(\lambda/2+B)^2\le t$ eventually, since $\lambda^2/\ell\to0$. Consequently
\[
 t(q-p)^2=\frac{E^2}{t\Delta^2}
   \le \frac{2M+2}{\Delta^2}=:K .
\]
In particular $q\in[\epsilon,1-\epsilon]$ eventually for
$\epsilon=\min(p,1-p)/2$.

By~\eqref{eq:shift},
$D/t=q\log(q/p)+(1-q)\log((1-q)/(1-p))$.
The inequality $\log u\le u-1$ gives
$q\log(q/p)\le q-p+(q-p)^2/p$.
Adding the counterpart for $1-q,1-p$ bounds $D$ from above.
In the reverse direction, $v\log(w/v)\le w-v$ applied to
$(q,p)$ and $(1-q,1-p)$ gives $D\ge0$. Thus
\[
 0\le D\le\frac{t(q-p)^2}{p(1-p)}\le\frac{K}{p(1-p)}.
\]
Take $B=A+\frac12\log(4/h)+K/(p(1-p))$ with $A$ from
Lemma~\ref{lem:compact}. Then
$tH(q)=\ell+\lambda/2+B-D\ge \ell+\frac12\log t+A$.
Finally $\Delta=r(\log y-\log x)$, so
\[
 rt \omega(q)=rt \omega(p)-E=t\log Z(r)-\ell-\tfrac12\lambda-B .
\]
Using $\log s=\ell+t \omega(q)+O(1)$ proves the lower bound.
\end{proof}

\begin{samepage}
\begin{theorem}[A logarithmic sample budget]\label{thm:budget}
If $c\le1/\log 2$, eventually no positive success is possible under
$t\le c\ell$. For fixed $c>1/\log 2$ put $s_c(n)=s_{\le\lfloor c\ell\rfloor}(n)$.
Take $r=\rho$ when $H(p_\rho)\ge1/c$. Otherwise there is a unique
$r\in(0,\rho)$ with $H(p_r)=1/c$. In both cases,
\begin{align}
 s_c(n)&=\Theta\!\left(n^{F_c}\ell^{-1/(2r)}\right),
 \qquad F_c=1+\frac{-1+c\log Z(r)}{r},\label{eq:budget-sharp}\\
 \lim_{n\to\infty}\frac{\log s_c(n)}{\log n}
 &=F_c=\max_{\substack{0<p<1\\H(p)\ge 1/c}} f(p).\label{eq:budget}
\end{align}
The unique maximizing density is $p_r$. If $H(p_\rho)<1/c$, then
$F_c<1-1/\rho$. The lower bound uses deterministic tests.
\end{theorem}
\end{samepage}
\begin{proof}
Equation~\eqref{eq:sample} rules out every $c\le1/\log 2$.
Above the threshold, $H(p_0)=\log2>1/c$, so continuity gives
an $r$ as stated. For any such $r$, the inequality
$v\log(w/v)\le w-v$ applied to $(p,p_r)$ and $(1-p,1-p_r)$ gives
\[
 H(p)+r \omega(p)\le\log Z(r)
\]
with equality exactly at $p=p_r$. Divide by $H(p)\ge1/c$ and use
$\log Z(r)\ge0$. This gives $f(p)\le F_c$, with equality at $p_r$
since either $Z(r)=1$ or $H(p_r)=1/c$. Any other choice must
therefore give the same density. In the second case $p_r\ne1/2$
and $\log((1-p_r)/p_r)=r(\log y-\log x)$ determines $r$ uniquely.
When $p_\rho$ is excluded, applying the strict inequality at $p=p_r$
with tilt $\rho$ gives $F_c<1-1/\rho$.

Equation~\eqref{eq:tilt-upper} with $t\le c\ell$ gives the upper bound.
When $H(p_r)>1/c$, we have $r=\rho$ and~\eqref{eq:achieve} at
$p_\rho$ fits the budget eventually. When $H(p_r)=1/c$, including
equality at $r=\rho$, take $t=\lfloor c\ell\rfloor$. Now
$0\le \ell-tH(p_r)<1/c$ and $p_r\ne1/2$. Apply
Theorem~\ref{thm:window} with $M=1/c^2$. Rounding $c\ell$ changes
$t\log Z(r)$ by at most $\log Z(r)$, which proves~\eqref{eq:budget-sharp}.
Taking logarithms gives~\eqref{eq:budget}.
\end{proof}

\section{Oscillations in the optimal probability}\label{sec:peaks}

Can the constant-factor estimates be replaced by asymptotic
equivalences? For the unrestricted optimum and the optimum with
a fixed budget coefficient $c>1/\log 2$, respectively, write
\begin{equation}\label{eq:normal}
 A_*(n)=\frac{s_*(n)}{n^{1-1/\rho} \ell^{-1/(2\rho)}},\qquad
 A_c(n)=\frac{s_c(n)}{n^{F_c} \ell^{-1/(2r)}} ,
\end{equation}
where $r$ is chosen as in Theorem~\ref{thm:budget}. Both sequences
stay bounded above and away from zero. We show that in several
regimes even the change from $n$ to $n+1$ precludes convergence.

\begin{theorem}[Recurrent drops]\label{thm:osc}
Let $A$ denote either sequence in~\eqref{eq:normal}.
If $\log x/\log y$ is rational, then for some $h>0$ and every
$\epsilon>0$,
\begin{equation}\label{eq:drop}
 A(n)>e^{h-\epsilon}A(n+1)\quad\text{for infinitely many }n.
\end{equation}
For $A_c$ the same conclusion holds for every positive path law
with $H(p_\rho)<1/c$, regardless of the log ratio.
In either case $A$ has no limit and
\[
 \frac{\limsup A(n)}{\liminf A(n)}\ge e^h .
\]
If $\log x,\log y,\log z\in h\mathbb Z$ for a given $h>0$, this
very $h$ works for both sequences and every $c>1/\log 2$.
The limsup-to-liminf ratio is at least $3$ for the equiprobable
law and at least $\ph$ for~\eqref{eq:law}.
\end{theorem}

\paragraph{The exact optimum.}
Write $s(n)$ for the optimum being considered.
Whenever positive success is possible the supremum is attained.
Indeed a success probability with $t$ samples is at most
$2n\max(x,y,z)^t$ by a single diagonal edge. Only finitely many
lengths can match or improve on any positive trial. Each length
allows finitely many lists and Proposition~\ref{prop:scale} attains
the optimum on each feasible pair. In particular this works for
$s_*(n)$ at every $n\ge3$ and for $s_c(n)$ at all large $n$.

For optimal lists let $a,b$ be the exponents attaining the two
minima in~\eqref{eq:scaled}. The logarithm of the selected mass
per edge is
\begin{equation}\label{eq:edge-log}
 D_n=\log s(n)-\log 2-\ell=a\log x+b\log y+j\log z,\qquad j=t-a-b.
\end{equation}
The minimizing indices are chosen independently, so we treat $j$ as a signed
integer. If all three logs lie in $h\mathbb Z$, then every strict
decrease of $D_n$ has size at least $h$. For the other cases we need
control of $j$.

\begin{lemma}\label{lem:penalty}
For either optimum the exponents can be chosen so that $|j|=O(1)$.
Under a strictly binding budget, $H(p_\rho)<1/c$, each optimal
length also satisfies $c\ell-t=O(1)$.
\end{lemma}
\begin{proof}
Take the diagonal edge in Lemma~\ref{lem:orders}, writing its counts
as $u,v,j_0=t-u-v$. The difference between its original and accepted
log masses is
\[
 E=(u-a)\log(x/z)+(v-b)\log(y/z).
\]
Both terms are nonnegative by the separate minima. When $x=z$ we
may take $a=u$, and when $y=z$ take $b=v$.

Use $r=\rho$ and $B=0$ for unrestricted success. Under a budget
use $r$ from Theorem~\ref{thm:budget} and $B=c\ell$.
Substituting $p=p_r$ in~\eqref{eq:converse} gives
\[
 r(u\log x+v\log y)\le -\ell-\tfrac12 \lambda+(t-j_0)\log Z(r)+O(1).
\]
Use $D_n=u\log x+v\log y+j_0\log z-E$ and retain the losses
discarded in~\eqref{eq:tilt-upper}. We get
\begin{equation}\label{eq:penalty}
 \begin{aligned}
 r\log s(n)\le{}&(r-1)\ell-\tfrac12 \lambda+B\log Z(r)+O(1)\\
 &-(B-t)\log Z(r)-j_0\bigl(\log Z(r)-r\log z\bigr)-rE .
 \end{aligned}
\end{equation}
The first line matches the lower bound up to a constant by
\eqref{eq:success} or~\eqref{eq:budget-sharp}.
In the unrestricted case the first penalty vanishes because
$Z(\rho)=1$. Under a budget we have $B=c\ell\ge t$.
Thus all three subtracted terms are nonnegative. The factor $\log Z(r)-r\log z$
is positive, so $j_0,E=O(1)$. The two individual penalties
then give $|u-a|,|v-b|=O(1)$, including the ties handled above.
This bounds $|j|$. Under a strictly binding budget $r<\rho$,
so $\log Z(r)>0$ also bounds $B-t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:osc}]
We first find $h>0$ such that every positive difference $D_n-D_{n+1}$
for large $n$ is at least $h$.
The common-lattice case follows from~\eqref{eq:edge-log}.
For the two examples the logs are all $-\log 3$, or are
$-2\log\ph$ and $-3\log\ph$, respectively.

For a rational log ratio choose $d>0$ with $\log x,\log y\in d\mathbb Z$,
by clearing denominators. By Lemma~\ref{lem:penalty} the differences
lie in finitely many translates of $d\mathbb Z$, since
$j_n-j_{n+1}$ is a bounded integer.
For a strictly binding budget we may instead write
\[
 D_n=t\log y+a\log(x/y)+j\log(z/y).
\]
Here $d=|\log(x/y)|>0$, since $x=y$ would give $p_\rho=1/2$.
The difference of successive optimal lengths is bounded by
Lemma~\ref{lem:penalty} and $\log(n+1)-\log n\to0$.
Thus the differences again lie in finitely many translates of
$d\mathbb Z$. Each translate $d\mathbb Z+w$ has a smallest positive
member $d(\lfloor-w/d\rfloor+1)+w$. Take the least of these as $h$.

There are infinitely many strict decreases, since $s(n)\le1$
implies $D_n\le-\log 2-\ell\to-\infty$. With $(F,r)=(1-1/\rho,\rho)$ or $(F_c,r)$
as in~\eqref{eq:normal},
\[
 \log A(n)=D_n+\log 2+(1-F)\ell+\lambda/(2r).
\]
The added terms change by $o(1)$ in a single step, since both
$\log n$ and $\log\log n$ do. Figure~\ref{fig:jump} illustrates
why the decreases persist. This proves~\eqref{eq:drop}. Comparing
its two sides with eventual upper and lower bounds arbitrarily close
to the upper and lower limits and letting $\epsilon$ decrease to zero
gives the ratio bound. The lower limit is positive, so convergence
is impossible.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\foreach \x/\txt in {0/{Per-edge log mass},7.6/{Normalized log probability}}{
 \node at (\x+2.15,1.15) {\txt};
}
\node (a) at (0,.4) {$D_n$};
\node (b) at (4.3,-.9) {$D_{n+1}$};
\node (c) at (7.6,.4) {$\log A(n)$};
\node (d) at (11.9,-.7) {$\log A(n+1)$};
\draw[thick,->] (a)--node[above,sloped] {drop $\ge h$} (b);
\draw[thick,->] (c)--node[above,sloped] {drop $>h-\epsilon$} (d);
\draw[->] (4.8,.4)--node[above]{normalize} (6.6,.4);
\end{tikzpicture}
\caption{A strict decrease at a sufficiently large index.
Sloping arrows advance the index by one. Normalization adds a function of the
index whose increment has magnitude below $\epsilon$.}
\label{fig:jump}
\end{figure}

\section{Which laws can two endpoints select?}\label{sec:setup}

In~\eqref{eq:scaled} we optimized the two tests for a fixed labelled cycle.
What is the best success probability for an arbitrary target law on
a finite edge set? Theorem~\ref{thm:value} expresses it as a minimum
over functions on distributions.

Let $E$ be a nonempty finite set of edges, with maps $\pi_{\mathrm L}:E\to I$
and $\pi_{\mathrm R}:E\to J$ giving the left and right endpoints in finite sets.
This notation allows different edges to have the same endpoints.
Write $\law(E)$ for the probability laws on $E$. For an edge $e$
drawn from $p\in\law(E)$, the left observer sees only $\pi_{\mathrm L}(e)$ and
accepts with probability $a_{\pi_{\mathrm L}(e)}$. The right observer sees only
$\pi_{\mathrm R}(e)$ and accepts with probability $b_{\pi_{\mathrm R}(e)}$. Each uses private
randomness, independent of the edge and of the other observer's
randomness. Both must accept for the edge to be kept. The edge keeps its original label.

Fix a target $q\in\law(E)$ in advance. A success probability $s\in[0,1]$
is \emph{feasible} if some $a\in[0,1]^I$, $b\in[0,1]^J$ satisfy
\begin{equation}\label{eq:filters}
 p_e a_{\pi_{\mathrm L}(e)} b_{\pi_{\mathrm R}(e)}=s q_e \qquad(e\in E).
\end{equation}
The left side is the probability of drawing $e$ and both accepting.
Summing gives $s$, and division by $s>0$ gives the conditional law $q$.
Zero is always feasible. The constraints cut out a closed subset of
a compact cube, so the largest feasible $s$ exists. Denote it by $V_q(p)$.

For a cycle, fix the sample count $t$ and both lists of distinct
words. Take $E$ to be all pairs of length-$t$ words, $p=Q_t$ and $q$
uniform on the $2n$ prescribed pairs. The endpoint maps are the two
word projections. When the lists form a crown,~\eqref{eq:scaled}
gives $V_q(p)$. The optimization defining $s_*(n)$ also ranges over
$t$ and the lists.

Call each fibre of $\pi_{\mathrm L}$ a row. A left test changes row masses while preserving the conditional law in each surviving row.

\begin{definition}\label{def:marginal}
Call $p,r\in\law(E)$ \emph{compatible on the left} if
$p_e r_d=p_d r_e$ whenever $\pi_{\mathrm L}(e)=\pi_{\mathrm L}(d)$.
Thus the conditional edge laws agree on every row given positive mass
by both laws. Indeed, summing in $d$ over such a row and dividing by
the two row masses gives equality of conditional probabilities.
Conversely, that equality gives the cross products, and a zero row
makes both products zero. Define right compatibility using $\pi_{\mathrm R}$.
Let $\mathcal F$ consist of the nonnegative functions
$F:\law(E)\to\RR$ satisfying
\[
 F(\theta p+(1-\theta)r)\ \ge\ \theta F(p)+(1-\theta)F(r)
 \qquad(0\le\theta\le1)
\]
whenever the pair is compatible on the left or on the right.
We call this property separate marginal concavity.
\end{definition}

\begin{theorem}[Optimal endpoint filtering]\label{thm:value}
For every $p,q\in\law(E)$,
\begin{equation}\label{eq:min}
 V_q(p)=\min\{F(p): F\in\mathcal F,\ F(q)=1\}.
\end{equation}
For fixed $q$ the same function $V_q$ attains the minimum for all $p$.
In particular, $V_q(p)$ is the largest coefficient $c$ such that
$F(p)\ge cF(q)$ for every $F\in\mathcal F$. Equivalently, $V_q$ is
the pointwise least member of $\mathcal F$ majorizing the reward
$\mathbf 1_{\{q\}}$.
\end{theorem}

Could different tests on compatible branches improve on a single pair? Corollary~\ref{cor:tree} shows that allowing all finite binary trees of
such splits leaves the feasible set unchanged. Every leaf
with positive success must itself yield $q$. Pooling different
conditional laws to obtain $q$ lies outside this statement.
Section~\ref{sec:observers} extends the result to any positive finite
number of observers and permits finite branching at each node.
Its dual formula explains why joint tests on independent instances
cannot increase the product of the two optima.

\paragraph{Related work.}
Liu, Cuff and Verd\'u~\cite[Defs.~3--6, Remark~4 and Prop.~1]{lcv}
study product changes of measure and alternating marginal concave
envelopes. They describe how successive one-sided changes reduce
to two factors, and how to obtain the envelope of a general reward
by iteration. Here we compute the envelope for a single target.
We combine tests for the same $q$ on compatible branches without losing success probability.

Ma and Ishwar~\cite[Def.~3 and Thm.~1]{mi} use marginal perturbations
to characterize a limiting rate reduction by a least majorant.
For independent sources at several terminals they characterize rate
reduction by separate concavity in the source marginals~\cite[Thm.~1]{mic}.
Filmus, Hatami, Li and You~\cite[Lemma~2 and \S4]{fhly} study local
concavity under messages in information complexity.

When each endpoint pair identifies at most one edge, the tests
in~\eqref{eq:filters} scale the rows and columns of the edge-mass
matrix by factors in $[0,1]$. Classical matrix scaling prescribes
row and column sums~\cite[Thm.~3.1]{idel}. Here the entire output
matrix is prescribed up to its total mass. Parallel edges in a cell
receive the same factors, but each has its own target mass. For a positive feasible mass the logarithms
of the active factors give linear constraints, used in
Section~\ref{sec:observers}. A comparison from quantum information
is Vidal's optimal probability for converting a bipartite pure
state by local operations and classical communication
\cite[Eq.~(3)]{vidal}. Our observers only retain or reject the
original labels and use no communication.

\section{Combining tests without revealing a mixture component}\label{sec:mix}

\begin{lemma}[Transfer]\label{lem:two}
If $F\in\mathcal F$ and $s$ is feasible in~\eqref{eq:filters}, then
$F(p)\ge s F(q)$.
\end{lemma}
\begin{proof}
The case $s=0$ follows from nonnegativity. First take a left test alone,
$p_e a_{\pi_{\mathrm L}(e)}=s q_e$, with $s>0$. Then $s q_e\le p_e$. If $s=1$,
equality of total masses gives $p=q$. Otherwise the rejected edges
have conditional law $r=(p-sq)/(1-s)$. For $\pi_{\mathrm L}(e)=\pi_{\mathrm L}(d)$ the acceptance
equations give $q_ep_d=q_dp_e$, hence $q_er_d=q_dr_e$.
Apply Definition~\ref{def:marginal} to $p=sq+(1-s)r$ and drop
the nonnegative term $(1-s)F(r)$.

For two tests let $t=\sum_e p_e a_{\pi_{\mathrm L}(e)}\ge s>0$ and
$z_e=p_e a_{\pi_{\mathrm L}(e)}/t$. The left test gives $F(p)\ge t F(z)$.
Since $z_e b_{\pi_{\mathrm R}(e)}=(s/t)q_e$, the right test gives
$F(z)\ge(s/t)F(q)$.
\end{proof}

\begin{lemma}[A common right test]\label{lem:mix}
Suppose $p^1,p^2$ are compatible on the left and each can select $q$
with probability $s_1,s_2$, respectively. For $0\le\theta\le1$ put
\[
 p=\theta p^1+(1-\theta)p^2,\qquad
 s=\theta s_1+(1-\theta)s_2.
\]
Then $s$ is feasible from $p$.
\end{lemma}
\begin{proof}
Choose tests $a^h,b^h$ for $p^h$ for $h=1,2$, taking $b^h=0$
when $s_h=0$. Write $i=\pi_{\mathrm L}(e)$ and $j=\pi_{\mathrm R}(e)$ when referring to edge $e$.
Figure~\ref{fig:mix} shows how a common right test leaves enough
mass for the target, with any surplus removed row by row on the left.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,line width=.6pt]
\node (p) at (0,0) {$p=\theta p^1+(1-\theta)p^2$};
\node (w) at (5.5,0) {$p_e b_{\pi_{\mathrm R}(e)}$};
\node (q) at (10,0) {$s q_e$};
\draw[->] (p)--node[above=2pt] {$b_j=\max\{b^1_j,b^2_j\}$} (w);
\draw[->] (w)--node[above=2pt] {$a_i$} (q);
\node at (5.5,-.55) {Proportional to $q$ on each positive target row};
\end{tikzpicture}
\caption{For a left-compatible mixture the arrows multiply each mass by the right and left
acceptance probabilities. Independent private coins give success
$s=\theta s_1+(1-\theta)s_2$.}
\label{fig:mix}
\end{figure}

\begin{samepage}
First fix $h$. On each row of positive $q$-mass the vector
$(p_e b^h_j)_e$ is proportional to $q$ on that row, with zero allowed
as a multiplier. This is immediate for $s_h=0$. Otherwise choose an
edge $d$ in the row with $q_d>0$. The equation at $d$ gives
$p^h_d>0$ and $a^h_i>0$. By linearity, left compatibility of $p^1,p^2$
gives $p_e p_d^h=p_d p_e^h$ for their mixture and either component.
Thus
$p_e=(p_d/p^h_d)p^h_e$ throughout the row, so
\[
 p_e b^h_j=\frac{p_d}{p^h_d}\frac{s_h}{a^h_i}\,q_e .
\]
This includes zero entries of $q$.
\end{samepage}

Now take $b_j=\max\{b^1_j,b^2_j\}$. On each such row the vector
$(p_e b_j)_e$ remains proportional to $q$, since it is the pointwise
maximum of two nonnegative multiples of that row. Moreover,
\begin{equation}\label{eq:dominate}
 p_e b_j\ge\theta p^1_e b^1_j+(1-\theta)p^2_e b^2_j
            \ge s q_e .
\end{equation}
For $s>0$ choose $a_i=sq_d/(p_d b_{\pi_{\mathrm R}(d)})$ using any $d$ as above.
By~\eqref{eq:dominate} the denominator is positive and the ratio belongs to $[0,1]$. Proportionality gives
\eqref{eq:filters} across the row. Set $a_i=0$ on all remaining rows.
For $s=0$ simply reject everything.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:value}]
Use optimal tests in Lemma~\ref{lem:mix} to obtain left marginal
concavity of $V_q$. Interchanging the endpoints gives right marginal
concavity. Also $V_q\ge0$, and accepting everything gives $V_q(q)=1$.
Lemma~\ref{lem:two} gives $F(p)\ge V_q(p)F(q)$ for all $F\in\mathcal F$.
For $F(q)\ge1$ this bounds $F(p)$ below by $V_q(p)$. Taking
$F=V_q$ gives equality in~\eqref{eq:min} and rules out any larger
coefficient.
\end{proof}

\begin{corollary}\label{cor:tree}
Allow a finite binary tree of splits of a source law into mixtures
of two compatible laws, choosing the side separately at each node.
At each leaf use a pair of tests for the same target $q$. Over all such trees, the attainable weighted averages of leaf
success probabilities are exactly the values feasible in~\eqref{eq:filters}.
\end{corollary}
\begin{proof}
Collapse each pair of sibling leaves by Lemma~\ref{lem:mix} or its
right counterpart, and repeat up to the root. Conversely, a tree
consisting of a single leaf permits any feasible pair.
\end{proof}

\begin{corollary}\label{cor:det}
Whenever two deterministic tests select $q$ with positive probability
$s$, that probability is optimal for the given labels.
\end{corollary}
\begin{proof}
Choose $e$ with $q_e>0$. Both tests must accept there, so $p_e=s q_e$.
Any competing probability $s'$ has $s'q_e\le p_e$.
\end{proof}

\section{Several observers and independent products}\label{sec:observers}

Can observers do better on two independent instances by testing both
observations together? We allow a nonempty finite set $H$ of observers.
Observer $i$ sees $\pi_i(e)\in I_i$ for a map $\pi_i:E\to I_i$ between
finite sets. Each uses independent private randomness as before. The
value $V_q(p)$ now maximizes $s\in[0,1]$ over tests $a_i:I_i\to[0,1]$
subject to
\begin{equation}\label{eq:observers}
  p_e\prod_{i\in H} a_i(\pi_i(e))=s q_e\qquad(e\in E).
\end{equation}
Again zero is feasible, compactness gives attainment, and summing
gives total success $s$. Use Definition~\ref{def:marginal} with $\pi_i$
to define compatibility at $i$. Write $\mathcal F_H$ for the nonnegative
functions on $\law(E)$ concave along compatible mixtures at each $i$.

\begin{theorem}\label{thm:observers}
For fixed $q$, the function $V_q$ is the least member of $\mathcal F_H$
majorizing $\mathbf 1_{\{q\}}$. For every $p$,
\[
 V_q(p)=\min\{F(p): F\in\mathcal F_H,\ F(q)=1\}.
\]
It is the largest coefficient in $F(p)\ge V_q(p) F(q)$ valid for
the whole class. Allowing finite trees of splits leaves the feasible set unchanged
if each node mixes laws pairwise compatible at one observer and
every leaf uses tests for the same $q$. The observer and the finite
branching degree may vary with the node.
\end{theorem}

\begin{proof}
For a feasible $s$, the argument with one test in Lemma~\ref{lem:two}
gives $F(p)\ge sF(q)$ by applying the tests successively.
Indeed, if $s>0$, the first test has success $t\ge s$ and the remaining
tests succeed with probability $s/t$ on its normalized survivors.
For $s=0$ use nonnegativity.

Suppose $p^1,p^2$ are compatible at $i$, with tests $a_j^b$ attaining
successes $s_b$. For $\theta_1,\theta_2\ge0$ summing to one set
$p=\sum_b\theta_b p^b$ and $s=\sum_b\theta_b s_b$.

If $s=0$ reject everything. Otherwise give branch $b$ weight
$\alpha_b=\theta_b s_b/s$, its share of the accepted mass.
To combine the other observers' products using local observations
alone, we use weighted geometric means. They commute with products,
so each $j\ne i$ can work separately. Put
\begin{equation}\label{eq:geometric}
  a_j(x)=\prod_b a_j^b(x)^{\alpha_b},\qquad
  B_e^b=\prod_{j\ne i}a_j^b(\pi_j(e)),\qquad
  B_e=\prod_b (B_e^b)^{\alpha_b}.
\end{equation}
Omit factors of weight zero. Then $B_e$ is the product of the new
tests other than $i$.

We check both the proportions and the mass left for observer $i$.
For $\pi_i(e)=\pi_i(d)$ and $\alpha_b>0$,
\[
 p_e B_e^b q_d=p_d B_d^b q_e .
\]
Indeed, multiply by $s_b$, substitute the two branch equations,
and use $p_e p_d^b=p_d p_e^b$. Taking weighted geometric means gives
$p_e B_e q_d=p_d B_d q_e$, including zero target entries.
Also $q_e\le (p_e^b/s_b)B_e^b$ on every such branch. Hence
\[
 q_e\le B_e\prod_{\alpha_b>0}(p_e^b/s_b)^{\alpha_b}
 \le B_e\sum_{\alpha_b>0}\alpha_b p_e^b/s_b
 \le B_e p_e/s .
\]
The middle inequality is weighted AM--GM. As in Lemma~\ref{lem:mix},
on a fibre containing $q_d>0$ set $a_i(\pi_i(d))=s q_d/(p_d B_d)$,
and reject on the other fibres.

For a split with more children, separate one child from the normalized
mixture of the rest, ignoring groups of weight zero. Compatibility
with that mixture follows by summing the cross products. Repetition
reduces the split to binary ones. Collapse the tree upwards, and use
a single leaf for the converse. Combining optimal tests proves that
$V_q\in\mathcal F_H$. Accepting everything gives $V_q(q)=1$, so the
transfer inequality and the choice $F=V_q$ finish the proof as in
Theorem~\ref{thm:value}.
\end{proof}

\subsection{A dual formula for positive success}

The logarithmic constraints below only see $D=\{e:q_e>0\}$.
We require positive success so that tests can also enforce the zeros
off $D$. Then $p_e>0$ on $D$. Put $r_e=\log q_e-\log p_e$ there
and extend $r$ arbitrarily off $D$.
For real functions $v_i$ on $I_i$ let
$(Av)_e=\sum_i v_i(\pi_i(e))$.
Call a linear functional $\Phi$ on $\RR^E$ admissible if
\begin{equation}\label{eq:dual}
 \begin{aligned}
  \Phi(z)&=c &&\text{if $z_e=c$ on $D$},\\
  \Phi(f\circ \pi_i)&\ge0 &&\text{for each $i$ and every $f:I_i\to[0,\infty)$}.
 \end{aligned}
\end{equation}
Equivalently $\Phi(z)=\sum_e\mu_e z_e$ for signed weights
supported on $D$, of sum one, with every marginal $(\pi_i)_*\mu$
nonnegative. Test the coordinate vectors and individual fibres
for necessity, and sum over fibres for sufficiency.

\begin{lemma}\label{lem:dual}
If $V_q(p)>0$, then
\[
 -\log V_q(p)=
 \min\{t:\exists v\ge0,\ r+Av=t\text{ on }D\}
 =\max_{\Phi\ \mathrm{admissible}}\Phi(r).
\]
\end{lemma}
\begin{proof}
A test family with success $s>0$ gives $r+Av=-\log s$ on $D$
by taking $v_i=-\log a_i$ at positive entries and zero elsewhere.
For any feasible $(t,v)$ in the minimum, applying $\Phi$ gives
$\Phi(r)\le t$ since $\Phi(Av)\ge0$.

Fix optimal tests $a$. We construct $\Phi$ attaining the bound.
Consider the subspace $P$ of vectors agreeing on $D$ with some $Aw$.
Let $C\subseteq P$ be the convex cone obtained by requiring in addition
that $w_i(x)\ge0$ whenever $a_i(x)=1$. If $Aw=c$ on $D$ with this
sign condition, then $c\ge0$. Indeed, for small $\delta>0$ change
each entry to $a_i(x)\exp(-\delta w_i(x))$. This preserves zeros
and stays in $[0,1]$ by the sign condition at one, continuity elsewhere
and finiteness. The new success $V_q(p)\exp(-\delta c)$ cannot
exceed $V_q(p)$.

On the subspace $K$ of vectors constant on $D$, evaluation at any
point of $D$ is thus nonnegative on $K\cap C$. Here $K\subseteq P$
since a single observer can supply a constant. We also have $K+C=P$.
Adding the same sufficiently large constant to every entry of
$w$ makes all entries nonnegative and changes $Aw$ by a constant.
The M.~Riesz extension theorem gives a linear functional on $P$
nonnegative on $C$ and agreeing with the evaluation on $K$.
Extend it linearly to $\RR^E$. The result is admissible because
$f\circ \pi_i\in C$ for $f\ge0$. For the logarithmic costs $v$ of
the optimal tests, both $Av$ and $-Av$ belong to $C$ since $v$
vanishes at all entries where $a_i(x)=1$. Thus $\Phi(Av)=0$,
giving the asserted equality and attainment.
\end{proof}

\begin{theorem}[Independent products]\label{thm:product}
Take two instances with the same observer set, on $E$ and $E'$
with maps $\pi_i$ and $\pi'_i$. Even if each $i$ tests
$(\pi_i(e),\pi'_i(e'))$ jointly,
\[
 V_{q\otimes q'}(p\otimes p')=V_q(p)V_{q'}(p').
\]
\end{theorem}
\begin{proof}
Multiplying optimal tests gives the lower bound. Suppose a joint
test family succeeds with probability $s>0$. Freeze $e'$ with
$q'_{e'}>0$. Then $p'_{e'}>0$ and the resulting tests on $E$
succeed with probability $s q'_{e'}/p'_{e'}$. Freezing in the other
direction also gives positive success.

For maximizers in Lemma~\ref{lem:dual} set
$\Psi(z)=\Phi\bigl(e\mapsto\Phi'(e'\mapsto z(e,e'))\bigr)$.
A constant on $D\times D'$ passes through both evaluations unchanged.
For a nonnegative function of $(\pi_i(e),\pi'_i(e'))$, the inner evaluation
gives a nonnegative function of $\pi_i(e)$, so the outer evaluation
is also nonnegative. Thus $\Psi$ is admissible. The product log ratio
equals $r_e+r'_{e'}$ on $D\times D'$, hence
\[
 -\log s\ge\Psi\bigl((e,e')\mapsto r_e+r'_{e'}\bigr)
 =\Phi(r)+\Phi'(r')=-\log\bigl(V_q(p)V_{q'}(p')\bigr).
\]
This gives the upper bound, which is automatic for zero success.
\end{proof}

\begin{corollary}\label{cor:catalyst}
An independent auxiliary law $\eta$ required back unchanged and
independent of the target gives
$V_{q\otimes\eta}(p\otimes\eta)=V_q(p)$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:product} with $p'=q'=\eta$ and use $V_\eta(\eta)=1$.
\end{proof}

\section{Scope and further questions}\label{sec:scope}

The shifts in~\eqref{eq:level-shift} suffice to answer Ning's
question. How small can a constant shift be?
For $k/t\to p\in(0,1)$, can induced cycles visit a fraction
approaching $1-p$ of the lower level? Is the lower limit bound
in Corollary~\ref{cor:overhead} sharp? When $\log x/\log y$ is
irrational, can $A_*$ converge, or $A_c$ for $H(p_\rho)\ge1/c$?
Where Theorem~\ref{thm:osc} rules out convergence, can we determine
the upper and lower limits?

\paragraph{Formalization and AI use.}
Use the version tag \texttt{v1.0.1}
at \url{https://github.com/ixixi/atg-papers} for this preprint and its Lean sources. The README and
\texttt{FORMALIZATION.md} give verification instructions and link
the results to Lean declarations. The proofs use Lean and Mathlib,
including Stirling's bounds, Sperner's theorem and the M.~Riesz
extension theorem. No conjectural input is needed for the results
of this paper. The library also treats the problem of selecting
a prescribed path from a larger graph, graph entropy maximization
and conditional comparisons over primes. These additional results
are separate from the arguments here.
AI systems contributed
constructions, proofs, drafting, formalization and checks.

\appendix

\section{Prescribing the proportions of the three letters}\label{sec:tags}

The proof of Theorem~\ref{thm:dense} gives a large dimension threshold
$d_\delta$ and a small guaranteed fraction $c_\delta$ of the level.
Here and in Appendix~\ref{sec:blocks} we give two alternatives with
explicit finite parameters. The first colors constant-weight sets
by a residue and adds positions for its binary expansion.
No density threshold is needed.

\begin{theorem}[Deterministic labels]\label{thm:tags}
Let $k,m,n,r$ be integers with $1\le k<m$, $3\le n\le\binom mk$ and
$r\ge\lceil\log_2 m\rceil$. With $t=m+6r$ samples there are
deterministic tests selecting a uniform $2n$-cycle. Every surviving
edge has counts
\begin{equation}\label{eq:counts}
 \begin{array}{c|ccc}
 &10&01&00\\\hline
 \text{count}& k+r&m-k-1+4r&1+r .
 \end{array}
\end{equation}
For any fixed $0<p<1$ take $r=\lceil\log_2 m\rceil$.
For all sufficiently large $n$ we may use
\begin{equation}\label{eq:length}
 \ell=\log n,\qquad \lambda=\log \ell,\qquad
 m=\left\lceil\frac{\ell+\lambda}{H(p)}\right\rceil,\qquad k=\lfloor mp\rfloor.
\end{equation}
The three counts are then $mp+O_p(\lambda)$, $m(1-p)+O_p(\lambda)$ and
$O_p(\lambda)$, respectively.
\end{theorem}

We first give the path fact underlying the construction. For $k\ge2$ this is
the uniform matroid case of edge-pancyclicity of matroid base
graphs~\cite{al}. The proof keeps track of both endpoints.

\begin{lemma}\label{lem:johnson}
Let $A,B$ be distinct $k$-subsets of an $m$-set with
$|A\cup B|=k+1$. For $2\le n\le\binom mk$ there is a list of $n$
distinct $k$-subsets starting with $A$ and ending with $B$, with
one exchange between successive sets.
\end{lemma}
\begin{proof}
Induct on $m$. If $k=1$ or $m-1$, every pair is adjacent and we
can choose any $n-2$ intermediate sets. Otherwise take
$c\in A\cap B$, $d\notin A\cup B$ and $a\in A\setminus B$.
If $n\le\binom{m-1}k$, avoid $d$. If $n\le\binom{m-1}{k-1}$,
retain $c$ throughout. In each case apply induction on the
remaining ground set.

Otherwise split by membership of $a$. Each layer has at least
three vertices, $n$ exceeds both sizes and does not exceed their
sum. Split $n=i+j$ with both parts at least two and fitting the
respective layers, for example by taking $i=\max(2,n-\binom{m-1}k)$.
In the layer containing $a$, go from $A$ to $A-c+d$ on $i$ vertices,
where the notation indicates one exchange. In the other layer go
from $B-c+d$ to $B$ on $j$ vertices. Induction supplies both paths,
and the two middle sets differ by the same exchange as $A,B$.
\end{proof}

\begin{proof}[Construction in Theorem~\ref{thm:tags}]
Close the list in Lemma~\ref{lem:johnson} to get cyclically ordered
sets $A_i$ on $[m]$. As in Graham and Sloane~\cite[(1)]{gs}, set
$\chi(A)=\sum_{a\in A}a\bmod m$. The $k$-subsets of a $(k+1)$-set
have distinct residues because they omit different elements.
Encode each residue in $r$ bits.

Color the indices $0,\ldots,n-2$ alternately with colors zero and
one, and give $n-1$ color two. Adjacent indices have different colors.
Use three disjoint blocks of $2r$ additional positions, one per
color. Within its own block a tag $B_i$ chooses one position per
pair according to the bits of $\chi(A_i)$. Set
\[
 S_i=A_i\sqcup B_i,\qquad T_j=S_j\cup S_{j+1}.
\]
As Figure~\ref{fig:tags} illustrates, a tag contained in $T_j$
must match one of the two entire bit strings. The corresponding
residue then identifies its main set inside $A_j\cup A_{j+1}$.
This proves~\eqref{eq:incidence}. The left size is $k+r$ and the
right hole size is $k+1+2r$, proving~\eqref{eq:counts} by
\eqref{eq:flat}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,line width=.55pt]
\foreach \x/\lab in {0/{A_j\cup A_{j+1}},4/{B_j},6.9/{B_{j+1}},9.8/{\varnothing}}{
  \draw (\x,0) rectangle +(2.7,.85);
  \node at (\x+1.35,.425) {$\lab$};
}
\node at (1.35,1.28) {Main positions};
\node at (8.25,1.28) {Three color blocks};
\node at (1.35,-.45) {$k+1$ holes};
\node at (5.35,-.45) {$r$ holes};
\node at (8.25,-.45) {$r$ holes};
\node at (11.15,-.45) {No holes};
\draw[->] (6.8,-.85) to[out=-150,in=-30] node[below] {Residue fixes the omitted element} (1.35,-.85);
\end{tikzpicture}
\caption{The holes of $R_j$, with color blocks permuted for display.
A passing left word needs $r$ tag positions in a single block.
It uses all holes of one occupied block. The arrow gives the
resulting restriction on the main positions.}\label{fig:tags}
\end{figure}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:tags}]
In~\eqref{eq:length}, $mH(p)\ge \ell+\lambda$ and
$m\le (2/H(p)+1)\ell$ for large $n$. Thus $\log m\le \lambda+O_p(1)$,
and the second bound of Lemma~\ref{lem:atoms} gives
$\log\binom mk\ge \ell$. Also $mp,m(1-p)\ge1$ eventually. Since $r\le1+\log_2 m$,
the count estimates follow from~\eqref{eq:counts}.
\end{proof}

\section{Short explicit labels and transfer coefficients}\label{sec:blocks}

The second construction uses mixed-radix Gray codes and
transversals as in Parida and Moura~\cite[Construction~6.7 and
Thm.~6.9]{pm}. It also lets us compare the sharp transfer
coefficients of Theorem~\ref{thm:value} for specific word spaces.

\begin{theorem}[Logarithmic sample count]\label{thm:blocks}
For $n\ge3$ put $k=\lceil\log_3 n\rceil$. With $t=3k$ samples, a deterministic
test on each word selects a uniform $2n$-cycle with probability
\begin{equation}\label{eq:blocks}
 \sigma_n=2n x^k z y^{2k-1}.
\end{equation}
Distinct left labels alone require $2^t\ge n$, hence $t\ge\lceil\log_2 n\rceil$.
\end{theorem}

\subsection*{One mark and two holes}

First use $t=n$ positions indexed cyclically and put
\begin{equation}\label{eq:words}
 L_i(r)=\mathbf 1_{r=i},\qquad R_j(r)=\mathbf 1_{r\notin\{j,j+1\}}.
\end{equation}
Accept exactly these left and right words. Figure~\ref{fig:cycle}
shows why an asymmetric path law can produce a uniform cycle.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, line width=.7pt]
  \node at (1.8,2.4) {Accepted words};
  \node at (8.25,2.4) {Coordinate pairs};
  \foreach \y/\index in {1.65/{j},.15/{j+1}} {
     \fill (1,\y) circle (2.2pt) node[left=4pt] {$L_{\index}$};
     \draw (1,\y)--(2.8,.9);
  }
  \fill (2.8,.9) circle (2.2pt) node[right=4pt] {$R_j$};
  \node at (8.25,.85) {\renewcommand{\arraystretch}{1.35}$\begin{array}{c|ccc|c}
       &j&j+1&\text{other }r&\text{mass}\\ \hline
     (L_j,R_j)&10&00&01&xz\,y^{n-2}\\
     (L_{j+1},R_j)&00&10&01&zx\,y^{n-2}
   \end{array}$};
\end{tikzpicture}
\caption{Entries give $(u_r,v_r)$, with $(00,10,01)$ of masses $(z,x,y)$. At $R_j$ the left mark must occupy one of the two holes.
The two choices swap the factors $x$ and $z$. Every remaining
coordinate contributes $y$.}
\label{fig:cycle}
\end{figure}
\begin{proposition}\label{prop:cycle}
The tests in~\eqref{eq:words} select a uniform cycle law $U_n$
with probability
\begin{equation}\label{eq:cycle}
 \tau_n=2n z x y^{n-2}.
\end{equation}
\end{proposition}
\begin{proof}
Left labels are distinct. Equality of two hole sets with $i\ne j$
would force $i=j+1$ and $j=i+1$, impossible since $n\ge3$.
At $R_j$ only marks at $j,j+1$ avoid a forbidden $11$.
The two allowed pairs have one $10$, one $00$ and $n-2$ copies
of $01$. Summing their common mass over the $2n$ distinct pairs gives
\eqref{eq:cycle}. Division by $\tau_n$ gives uniformity.
\end{proof}

\subsection*{Several blocks with only one choice to make}

We use the transversal sets of Parida and Moura
\cite[(10), Construction~6.7 and Lemma~6.8]{pm}, first with blocks
of size three. Their Theorems~6.9 and~6.12 give cycle constructions
with mixed block sizes. We include the combinatorial argument to track
the probability of each surviving pair.

The single mark of~\eqref{eq:words} takes $n$ positions to encode $n$
possibilities. Instead give the left word one mark in each block of
three positions. We can leave just two choices for the entire left word
by offering a choice in only one block. This suggests
using consecutive ternary labels that differ in one coordinate.

\begin{lemma}\label{lem:ternary}
For $3\le n\le3^k$ there are distinct words
$w_0,\ldots,w_{n-1}\in\{0,1,2\}^k$ such that $w_j$ and $w_{j+1}$
differ in exactly one position, including across the closing edge.
\end{lemma}

This is a special case of edge-pancyclicity of the ternary cube
\cite{cube}. We give a direct construction to specify how the
labels may be chosen.
\begin{proof}
For every $2\le n\le 3^k$ we construct a simple path on $n$ vertices
from $a0\cdots0$ to $b0\cdots0$ for any two different first symbols.
Joining its ends gives the claim for $n\ge3$.
For $n=2,3$ use a single edge or go through the third symbol, always
keeping the tail zero. This also handles $k=1$.

Induct on $k$, with $k\ge2$ and $m=3^{k-1}$. Each first symbol
specifies a layer of size $m$. Abbreviate the three tails
$00\cdots0,10\cdots0,20\cdots0$ by $A,B,C$.
For $4\le n\le2m$ split $n=i+j$ as evenly as possible, so
$2\le i,j\le m$. By induction take a path of $i$ vertices
from tail $A$ to $B$ in layer $a$, then one of $j$ vertices
from $B$ to $A$ in layer $b$. The join changes only the first symbol.

For $2m<n\le3m$, split $n-m=i+j$ in the same manner,
since $4\le m+1\le n-m\le2m$. Use layers $a$, the third symbol, and $b$
in order, with paths on $i,j,m$ vertices and respective tail
transitions $A$ to $B$, $B$ to $C$, and $C$ to $A$.
Each layer is used once, so the paths concatenate without repetitions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
Choose the labels of Lemma~\ref{lem:ternary}. Let $L_i$ mark
position $w_i(r)$ in each block $r$ of three bits. Let $R_j$
have holes precisely at the union of the marks of $L_j$ and $L_{j+1}$.
Each observer accepts exactly the listed words on that side.
Figure~\ref{fig:blocks} illustrates the construction.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line width=.6pt]
\node at (0,1.9) {A common symbol};
\node at (6,1.9) {The changed symbol};
\foreach \x/\a/\b/\c in {0/100/100/011,6/100/010/001}{
  \foreach \y/\lab/\bits in {1.35/{L_j}/\a,.8/{L_{j+1}}/\b,.05/{R_j}/\c}{
    \node[anchor=east] at (\x-1,\y) {$\lab$};
    \node at (\x,\y) {\large\ttfamily\bits};
  }
  \draw (\x-2,.45)--(\x+1.5,.45);
}
\node at (0,-.55) {One hole, factor $xy^2$};
\node at (6,-.55) {Two holes, factor $xzy$};
\end{tikzpicture}
\caption{Blocks up to a permutation of positions.
A left word passing its test has one mark per block.
To fit the holes of $R_j$, its mark is forced in each common block
and has two choices in the changed block. The right word has ones at all remaining positions.}
\label{fig:blocks}
\end{figure}

Every word passing the left test has one mark per block.
To fit the holes of $R_j$, it must agree with both labels in each
common block and with one label in the changed block.
\par This leaves exactly $L_j$ and $L_{j+1}$. Left labels are distinct by construction.
If $R_i=R_j$ with $i\ne j$, their neighbours would give the same
unordered pair of indices, impossible by the argument in
Proposition~\ref{prop:cycle}.
Each of the $2n$ surviving pairs has $k$ coordinates $10$, one $00$,
and $2k-1$ coordinates $01$. Their common mass gives~\eqref{eq:blocks}
and conditional uniformity. Finally, $n$ distinct left words require
at least $n$ of the $2^t$ binary labels.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:cycle}
Write $W_n$ for the cycle law of Theorem~\ref{thm:blocks} for a fixed
choice of labels. For each $t$ let $F_t\in\mathcal F$ on the laws
of pairs of length-$t$ words, with the two word projections as
endpoint maps. Then
\[
 F_n(Q_n)\ge\tau_n F_n(U_n),\qquad
 F_{3k}(Q_{3k})\ge\sigma_n F_{3k}(W_n).
\]
Each coefficient is optimal for its own labelled target.
For the path law~\eqref{eq:law},
\begin{equation}\label{eq:cycle-gold}
 \tau_n=2n\ph^{-(2n+1)},\qquad
 \sigma_n=2n\ph^{-(6k+1)}.
\end{equation}
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cor:det} to each deterministic pair and
Theorem~\ref{thm:value} on its word space. Substitute $z=\ph^{-3}$
and $x=y=\ph^{-2}$ into the two probabilities.
\end{proof}
\end{samepage}

For $128$ edges, put $n=64$, so the ternary construction uses
$k=4$. Compare both constructions with the certificate in
Theorem~\ref{thm:nine} at $\starP$.
\begin{equation}\label{eq:numeric}
\begin{array}{lcc}
\toprule
 &\text{Samples}&\text{Success probability}\\
\midrule
\text{One mark}&64&128\ph^{-129}\ \approx 1.41\cdot10^{-25}\\
\text{Ternary blocks}&12&128\ph^{-25}\ \approx 7.63\cdot10^{-4}\\
\text{Nine positions}&9&128\ph^{-19}\ \approx 0.01369130\\
\bottomrule
\end{array}
\end{equation}
The identity $(\ph^{-1})^2+\ph^{-1}=1$ gives
$0.6180339887<\ph^{-1}<0.6180339888$.
Raising these bounds to the indicated powers verifies the roundings.
In particular $0.013691295<128\ph^{-19}<0.013691305$.
The last probability exceeds the second by a factor
$\ph^6$ between $17.94$ and $17.95$.

\begin{remark}[Comparing different word spaces]\label{rem:units}
For each $t\in\{9,12,64\}$ let $F_t$ be as in
Corollary~\ref{cor:cycle}. Suppose the three labelled cycle laws
in~\eqref{eq:numeric} have the same value $v$ under their respective
functions. Suppose also that a common real constant $D_0$ satisfies
$F_t(Q_t)\le tD_0$ at each of these lengths.
Then a success probability $s$ at length $t$ gives
$D_0\ge(s/t)v$. Relative to the one-mark coefficient,
the coefficients $s/t$ for the second and third rows of
\eqref{eq:numeric} are larger by factors
$\tfrac{16}{3}\ph^{104}$ and $\tfrac{64}{9}\ph^{110}$, respectively.
Separate concavity is imposed on each word space individually.
Both the common value and the bound involving $D_0$ are extra
hypotheses.
\end{remark}

\subsection*{When two positions suffice in some blocks}

\begin{proposition}[Mixed blocks]\label{prop:mixed}
Let $n\ge3$, $b\ge0$ and $k\ge1$ be integers with
$2^{b+1}\le n\le 2^b3^k$. For $t=2b+3k$ and $m=b+k$,
deterministic tests select a uniform $2n$-cycle with probability
\begin{equation}\label{eq:mixed}
 2n x^m z y^{t-m-1}.
\end{equation}
This is optimal for the resulting labels. For example, the block
sizes in~\cite[Example~6.14]{pm} give $b=k=2$ and $n=36$.
They use ten samples with probability $72x^4zy^5$, while the
all-ternary construction uses twelve.
\end{proposition}
\begin{proof}
Use $b$ binary symbols followed by $k$ ternary symbols. As in
Lemma~\ref{lem:ternary}, construct a simple path on $n$ vertices
from the all-zero word to the word with just its first symbol
changed to one. Intermediate paths may have just two vertices.
For $b=0$ use the path construction in that lemma.
For $b>0$ split $n$ as evenly as
possible. Both parts lie between $2^b=2^{(b-1)+1}$ and $2^{b-1}3^k$. Use the
two layers with first symbols zero and one. In the first layer
take the path given by induction on the tails. In the second,
reverse the path of the other size, interchanging its tail endpoints.
The join and the closing edge each change only the leading symbol.

Use the preceding three-position construction on these $m$ symbols.
In the first $b$ blocks the third position is always $01$ on the
listed pairs. Deleting those positions preserves distinctness on
each side. The mass of any listed pair before deletion is $y^b$
times its mass afterwards. Thus forbidden pairs still have zero
mass and every surviving pair has mass $x^m z y^{t-m-1}$.
Summing gives~\eqref{eq:mixed}. Apply Corollary~\ref{cor:det}.
\end{proof}


\begin{thebibliography}{99}
\bibitem{al}
B. Alspach and G. Liu.
\href{https://doi.org/10.1007/BF01788672}{\emph{Paths and cycles in matroid base graphs}}.
Graphs and Combinatorics 5 (1989), 207--211.

\bibitem{bollobas}
B. Bollob\'as.
\href{https://doi.org/10.1007/BF01904851}{\emph{On generalized graphs}}.
Acta Mathematica Academiae Scientiarum Hungaricae 16 (1965), 447--452.

\bibitem{bollobasbook}
B. Bollob\'as.
\href{https://www.math.ucdavis.edu/~deloera/MISC/LA-BIBLIO/trunk/Bollobas/Bollobas.pdf}{\emph{Extremal graph theory}}.
In \emph{Handbook of Combinatorics}, Ch.~23, Elsevier, 1995.

\bibitem{egp}
P. Erd\H{o}s, A. W. Goodman and L. P\'osa.
\href{https://doi.org/10.4153/CJM-1966-014-3}{\emph{The representation of a graph by set intersections}}.
Canadian Journal of Mathematics 18 (1966), 106--112.

\bibitem{fhly}
Y. Filmus, H. Hatami, Y. Li and S. You.
\emph{Information complexity of the AND function in the two-party,
and multiparty settings}.
\href{https://arxiv.org/abs/1703.07833v1}{arXiv:1703.07833v1}, 2017.

\bibitem{gs}
R. L. Graham and N. J. A. Sloane.
\href{https://fanchunggraham.ucsd.edu/ron/papers/80_05_constant_weight.pdf}{\emph{Lower bounds for constant weight codes}}.
IEEE Transactions on Information Theory 26 (1980), 37--43.

\bibitem{cube}
S.-Y. Hsieh, T.-J. Lin and H.-L. Huang.
\href{https://doi.org/10.1007/s11227-007-0133-5}{\emph{Panconnectivity and edge-pancyclicity of 3-ary $n$-cubes}}.
Journal of Supercomputing 42 (2007), 225--233.

\bibitem{idel}
M. Idel.
\emph{A review of matrix scaling and Sinkhorn's normal form for matrices and positive maps}.
\href{https://arxiv.org/abs/1609.06349v1}{arXiv:1609.06349v1}, 2016.

\bibitem{lcv}
J. Liu, P. Cuff and S. Verd\'u.
\emph{Secret key generation with limited interaction}.
\href{https://arxiv.org/abs/1601.00899v3}{arXiv:1601.00899v3}, 2017.

\bibitem{mi}
N. Ma and P. Ishwar.
\emph{The infinite-message limit of two-terminal interactive source coding}.
\href{https://arxiv.org/abs/0908.3512v4}{arXiv:0908.3512v4}, 2012.

\bibitem{mic}
N. Ma and P. Ishwar.
\emph{Infinite-message interactive function computation in collocated networks}.
\href{https://arxiv.org/abs/1001.1763v2}{arXiv:1001.1763v2}, 2010.

\bibitem{ning}
B. Ning.
\emph{Kohayakawa's conjecture and clique coverings of complements of paths and cycles}.
\href{https://arxiv.org/abs/2608.11132v1}{arXiv:2608.11132v1}, 2026.

\bibitem{nss}
J. A. Noel, A. Scott and B. Sudakov.
\href{https://doi.org/10.1016/j.jcta.2017.08.019}{\emph{Supersaturation in posets and applications involving the container method}}.
Journal of Combinatorial Theory, Series A 154 (2018), 247--284.

\bibitem{pm}
P. Parida and L. Moura.
\emph{Cover-free families on graphs}.
\href{https://arxiv.org/abs/2605.12634v3}{arXiv:2605.12634v3}, 2026.

\bibitem{trotter}
W. T. Trotter.
\href{https://trotter.math.gatech.edu/papers/100.pdf}{\emph{Graphs and partially ordered sets:
recent results and new directions}}.
Congressus Numerantium 116 (1996), 253--278.

\bibitem{vidal}
G. Vidal.
\emph{Entanglement of pure states for a single copy}.
\href{https://arxiv.org/abs/quant-ph/9902033v2}{arXiv:quant-ph/9902033v2}, 1999.

\end{thebibliography}
\end{document}